\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{array,booktabs}
\usepackage[top=1in,left=1in,right=1in,bottom=0.83in]{geometry}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,positioning,decorations.pathreplacing}
\usepackage{multicol}
\usepackage{needspace}
\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\DeclareUrlCommand\lean{\urlstyle{tt}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\eps}{\varepsilon}
\newcommand{\col}{\mathcal{C}}        % set of colours
\newcommand{\early}{\mathcal{C}'}     % early colours
\newcommand{\final}{\mathcal{C}''}    % final colours
\newcommand{\Good}{\mathcal{G}}       % good event
\newcommand{\Hyp}{\mathcal{H}}
\newcommand{\Mat}{\mathcal{M}}

\newcommand{\obj}{\mathcal{L}}
\newcommand{\tm}{\mathbf{t}}          % random time
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Ent}{H}
\DeclareMathOperator{\per}{per}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\leanstatus}{Theorems~\ref{thm:latin}, \ref{thm:onefact} and~\ref{thm:ball} have been verified in Lean~4 with the library Mathlib (version 4.36.0 of both), without any additional hypothesis. The code is in the folder \lean{latin-marginals/lean} of the repository \url{https://github.com/emmavine/asymptotic-combinatorics}. The statements are \lean{Marginals.Full.latin_marginals_interior}, \lean{Marginals.Factor.factorization_marginals_interior}, \lean{Marginals.latin_marginals} and \lean{Marginals.factorization_marginals}; the bounds \eqref{eq:radii} have been verified as well. The formal proofs depend only on the three standard axioms of Lean. Nothing else in this paper has been verified formally: neither Theorem~\ref{thm:entropy} on the entropy, nor Theorems~\ref{thm:hamilton}, \ref{thm:small} and~\ref{thm:sharp}, nor the corollaries.}

\tikzset{
  pt/.style={circle,draw,fill=black,inner sep=0pt,minimum size=4pt},
  old/.style={very thick},
  gone/.style={dashed,thick,red!70!black},
  new/.style={very thick,blue!65!black},
}

\pdftrailerid{}
\hypersetup{pdftitle={Prescribing the marginals of a random Latin square},pdfauthor={Emma Vine}}

\begin{document}

\title[Marginals of random Latin squares]{Prescribing the marginals of a random Latin square}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\subjclass[2020]{Primary 05B15; Secondary 05C70, 05C45, 52B12, 60C05}
\keywords{Latin square, tristochastic array, random permutation, entropy, planar assignment polytope, one-factorization, round-robin tournament, Hamilton decomposition}

\begin{abstract}
If $L$ is a random Latin square of order $n$, the numbers $w_{ijk}=\Prob(L(i,j)=k)$ form a nonnegative array all of whose line
sums are equal to one. Not every such array arises in this way. We prove that for every $c>0$ there is $\kappa>0$ such that, if $n$ is large, every
nonnegative array with line sums one and with entries between $c/n$ and $\kappa/\log n$ is exactly the array of probabilities of a
random Latin square. The symbols are placed one after the other; at each step Birkhoff's theorem gives a random permutation with prescribed conditional probabilities. The proof is short and, apart from Birkhoff's theorem, self-contained, and the theorem has been verified in Lean~4. We also show that for every $\eta>0$, if $\kappa$ is small enough depending on $c$ and $\eta$, the random Latin square can be chosen
with entropy at least $-\sum w\log w-(2+\eta)n^2$, where the constant $2$ is optimal, and close to $w$ on all boxes with probability at least $1-\eta$. A lower bound on the entries is necessary. The same theorem holds for one-factorizations of complete graphs, that is, for schedules of round-robin
tournaments in which the probability that a given match takes place in a given round is prescribed; it has also been verified in Lean. We prove it here with theorems of Edmonds and of K\"uhn and Osthus, which the formal proof does not use. With a theorem of Ehard, Glock and Joos we prove a similar result for Hamilton decompositions.
\end{abstract}

\maketitle
\markboth{\MakeUppercase{Marginals of random Latin squares}}{\MakeUppercase{Marginals of random Latin squares}}

\setcounter{tocdepth}{1}
\begin{multicols}{2}\footnotesize\tableofcontents\end{multicols}

\section{Introduction}\label{sec:intro}

\subsection{The question}
A \emph{Latin square} of order $n$ is an $n\times n$ array $L$ with entries in $[n]=\{1,\dots,n\}$ in which every symbol appears once
in each row and once in each column. Let $L$ be a random Latin square, with any distribution, and put
\[
w_{ijk}=\Prob\bigl(L(i,j)=k\bigr)\qquad(i,j,k\in[n]).
\]
These numbers are nonnegative, and since each symbol appears once in each row and column,
\begin{equation}\label{eq:tri}
\sum_{k}w_{ijk}=1,\qquad\sum_{j}w_{ijk}=1,\qquad\sum_iw_{ijk}=1 .
\end{equation}
A nonnegative array satisfying \eqref{eq:tri} is called \emph{tristochastic}. We ask for the converse. When is a tristochastic array
$w$ \emph{realizable}, that is, when is there a random Latin square with $\Prob(L(i,j)=k)=w_{ijk}$ for all $i,j,k$? Equivalently, when
is $w$ a convex combination of Latin squares, regarded as arrays of zeros and ones?

One dimension lower, the theorem of Birkhoff and von Neumann says that every doubly stochastic matrix is the matrix of
probabilities $\Prob(\sigma(i)=j)$ of a random permutation $\sigma$. For Latin squares this fails already for $n=3$. In the array
\begin{equation}\label{eq:vertex}
\begin{array}{|c|c|c|}\hline
\{1,3\}&2&\{1,3\}\\\hline
\{2,3\}&\{1,3\}&\{1,2\}\\\hline
\{1,2\}&\{1,3\}&\{2,3\}\\\hline
\end{array}
\end{equation}
each symbol of a cell with two symbols has weight $\frac12$, and the single symbol has weight $1$. This array is tristochastic, but no Latin square is contained
in it (Section~\ref{sec:sharp}). We show that failures of this kind disappear for large $n$ as soon as the entries are neither too small nor
too large.

\subsection{Latin squares}

\begin{theorem}\label{thm:latin}
For every $c>0$ there are $\kappa>0$ and $n_0$, depending only on $c$, such that for $n\ge n_0$ every tristochastic array $w$ of order $n$ with
\[
\frac cn\le w_{ijk}\le\frac\kappa{\log n}\qquad\text{for all }i,j,k
\]
is realizable.
\end{theorem}

The average entry is $1/n$, so the entries may be a constant factor below the average, and much larger than the average: for fixed $\beta>0$ and $C$, the upper bounds
$n^{-\beta}$ and $C/n$ are allowed when $n$ is large. In particular, for every $\delta<1$ and $n\ge n_0(\delta)$, all tristochastic arrays whose entries differ from $1/n$ by at most
$\delta/n$ are realizable. The probabilities are exactly $w_{ijk}$, with no error term. Theorem~\ref{thm:latin} has been verified in Lean~4 (Section~\ref{sec:formal}). Its proof uses only Birkhoff's theorem and elementary estimates.

The upper bound $\kappa/\log n$ cannot be replaced by a constant which is independent of $c$; this follows from Theorem~\ref{thm:sharp}(b) below. We do not know whether it can be replaced by a constant $\kappa(c)$.

The random Latin square can also be chosen almost as random as its probabilities permit. Logarithms are natural, $\Ent(L)$ is the entropy of the random variable $L$, and
\[
\Ent(w)=-\sum_{i,j,k}w_{ijk}\log w_{ijk} .
\]

\begin{theorem}\label{thm:entropy}
For all $c,\eta>0$ there are $\kappa>0$ and $n_0$ such that for $n\ge n_0$ and every tristochastic $w$ with $c/n\le w\le\kappa/\log n$ there is a random Latin square $L$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Prob(L(i,j)=k)=w_{ijk}$ for all $i,j,k$.
\item $\Ent(L)\ge\Ent(w)-(2+\eta)n^2$.
\item With probability at least $1-\eta$, for all $I,J,K\subset[n]$ the number of $(i,j)\in I\times J$ with $L(i,j)\in K$ differs from $\sum_{I\times J\times K}w_{ijk}$ by at most $\eta n^2$.
\end{enumerate}
Moreover every random Latin square with property \textup{(i)} satisfies $\Ent(L)\le\Ent(w)-(2-\eta)n^2$.
\end{theorem}

For $w=\frac1n$ the statement (ii) says that there are at least $(n/\mathrm e^{2+\eta})^{n^2}$ Latin squares, which is the right order; see for instance \cite[Theorem~1.8]{Kee18}, for two-dimensional permutations. In general we obtain the following.

\begin{corollary}\label{cor:count}
Let $c,\eta>0$, let $\kappa$ be as in Theorem~\ref{thm:entropy}, let $n$ be large and let $w$ be tristochastic of order $n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $c/n\le w\le\kappa/\log n$, then $\displaystyle\sum_L\prod_{i,j}w_{i,j,L(i,j)}=\mathrm e^{-(2\pm\eta)n^2}$, where $L$ runs over all Latin squares of order $n$.
\item Let $C>0$. If $c/n\le w\le C/n$ and $n\ge n_1(c,C,\eta)$, then there are at least $\exp(\Ent(w)-(2+\eta)n^2)$ Latin squares which satisfy the property in \textup{(iii)}.
\end{enumerate}
\end{corollary}

Part (b) is a theorem of Traverso Gianini \cite[Theorem~3.1]{TG26}; see \S\ref{ss:related}.

\subsection{Tournaments and Hamilton decompositions}
A \emph{one-factorization} of the complete graph $K_N$, with $N$ even, is a partition of its edges into $N-1$ perfect matchings. These are the rounds of a round-robin tournament between $N$ teams: every two teams meet once, and every team plays once in
each round. We number the rounds by a set $\col$ of $N-1$ \emph{colours}.

\begin{theorem}\label{thm:onefact}
For every $c>0$ there are $\kappa>0$ and $N_0$ such that the following holds for every even $N\ge N_0$. Let $w(e,\gamma)$, for $e\in E(K_N)$ and
$\gamma\in\col$, be numbers in $[\frac cN,\frac\kappa{\log N}]$ with
\begin{equation}\label{eq:factsums}
\sum_{\gamma\in\col}w(e,\gamma)=1\quad\text{for every edge }e,\qquad\sum_{e\ni v}w(e,\gamma)=1\quad\text{for every vertex $v$ and colour }\gamma .
\end{equation}
Then there is a random one-factorization $(F_\gamma)_{\gamma\in\col}$ of $K_N$ with $\Prob(e\in F_\gamma)=w(e,\gamma)$ for all $e$ and $\gamma$.
\end{theorem}

So one can prescribe, for each match, the probability that it takes place in each round, subject to the two obvious conditions and to the bounds on the entries. Theorem~\ref{thm:onefact} has been verified in Lean as well, by a proof which differs from the one of Section~\ref{sec:fact} and depends on no published theorem outside Mathlib (Section~\ref{sec:formal}). If $N$ is odd, $K_N$ can be partitioned into $(N-1)/2$ Hamilton cycles.

\begin{theorem}\label{thm:hamilton}
Let $c>0$ and $0<\beta<1$. There is $N_0$ such that the following holds for every odd $N\ge N_0$. Let $\col$ be a set of $(N-1)/2$ colours and let
$w(e,\gamma)\in[c/N,N^{-\beta}]$ be such that $\sum_\gamma w(e,\gamma)=1$ for every edge $e$ of $K_N$ and $\sum_{e\ni v}w(e,\gamma)=2$ for every
vertex $v$ and colour $\gamma$. Then there is a random partition of $E(K_N)$ into Hamilton cycles $(H_\gamma)_{\gamma\in\col}$ with
$\Prob(e\in H_\gamma)=w(e,\gamma)$ for all $e$ and $\gamma$.
\end{theorem}

The method of this last proof also gives a smaller lower bound for Latin squares, at the price of a smaller upper bound.

\begin{theorem}\label{thm:small}
For every $0<\beta<1$ there are $\kappa'>0$ and $n_0$ such that for $n\ge n_0$ every tristochastic array of order $n$ with $n^{-1-\kappa'}\le w\le n^{-\beta}$ is realizable.
\end{theorem}

These three theorems form the second part of the paper (Sections~\ref{sec:fact} and~\ref{sec:ham}). The proofs given there depend on published theorems which we quote and do not prove. Of these three theorems, \emph{only Theorem~\ref{thm:onefact} has been verified formally}, by a different proof (Section~\ref{sec:formal}).

\subsection{Limits, and an elementary version}
Some lower bound on the entries is necessary, and one cannot come too close to zero.

\begin{theorem}\label{thm:sharp}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $N\ge6$ with $N\equiv2\pmod4$, and let $1-\frac2N<\delta\le1$. There are weights $w$ which satisfy \eqref{eq:factsums} and $\abs{w-\frac1{N-1}}\le\frac{\delta}{N-1}$, but which are not the probabilities of a random one-factorization.
\item Let $s$ be odd, $m\ge1$ and $n=3sm$. There is a tristochastic array of order $n$ with entries at most $1/s$ whose support contains no Latin square.
There is also a tristochastic array of order $n$ with all entries between $\frac1{10s^2n}$ and $\frac1s$ which is not realizable.
\end{enumerate}
\end{theorem}

Close to the constant array there is a much simpler argument, with an explicit constant and for all sizes.

\begin{theorem}\label{thm:ball}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $n$ be even. Every tristochastic array of order $n$ with $\abs{w_{ijk}-\frac1n}\le\frac1{8n}$ for all $i,j,k$ is realizable.
\item Let $N$ be divisible by $4$. If $w$ satisfies \eqref{eq:factsums} and
$\abs{w(e,\gamma)-\frac1{N-1}}\le\frac1{8(N-1)}$ for all $e,\gamma$, then there is a random one-factorization of $K_N$ with
$\Prob(e\in F_\gamma)=w(e,\gamma)$ for all $e,\gamma$.
\end{enumerate}
\end{theorem}

This theorem has also been verified in Lean. Section~\ref{sec:cons} contains two direct consequences of the main theorems, on pairwise disjoint random permutations and on random Latin squares with a given density. Section~\ref{sec:questions} contains two questions, one of them on Steiner triple systems.

\subsection{Related work}\label{ss:related}
\emph{Filling the square row by row.} The recent preprint of Traverso Gianini~\cite{TG26} proves a large deviation principle for uniform Latin squares, and for this a lower bound for the number of Latin squares close to a given profile, that is, Corollary~\ref{cor:count}(b). There too the square is filled row by row: at each step the conditional profile is corrected
to a doubly stochastic matrix, a random permutation is drawn from it, the last rows are filled uniformly, and the entropy is computed as in our Section~\ref{sec:entropy}. The upper bound for the entropy in Theorem~\ref{thm:entropy} is also there in substance \cite[(7.3)--(7.3a)]{TG26}. These parts of our argument are therefore not new. That preprint announces a formalization in Lean as well. Its estimates for the construction concern sums of absolute errors over the whole matrix, and they do not give the probability
of a single event $L(i,j)=k$. What is new here, as far as we know, is that the probability of every single entry is prescribed, and exactly, for entries up to $\kappa/\log n$ and with an entropy which is optimal up to $\eta n^2$, and that there are analogues for $K_N$.

\emph{Arrays that are constant on blocks.} Partition the rows, the columns and the symbols into classes $R_a$, $C_b$, $S_c$, and let $w$ be
constant on each block $R_a\times C_b\times S_c$. If all the numbers $M_{abc}=\sum_{R_a\times C_b\times S_c}w$ are integers, then by a theorem of Hilton~\cite{Hil87}, quoted as Theorem~4 in~\cite{CV12}, there is
a Latin square with exactly $M_{abc}$ cells of $R_a\times C_b$ containing a symbol of $S_c$. Permuting the rows, the columns and the symbols at random inside their classes, one obtains
a random Latin square with $\Prob(L(i,j)=k)=w_{ijk}$, without any bound on the entries. For a bounded number of classes, Traverso Gianini~\cite{TG26b} counts the Latin squares with given numbers $M_{abc}$, and the one-factorizations and Steiner triple systems with similar exact statistics. Theorem~\ref{thm:latin} requires no such structure.

\emph{Other work.} The tristochastic arrays form the linear relaxation of the \emph{planar three-index assignment problem}. For three-way tables with prescribed line sums and few admissible cells on each line, Yu~\cite{Yu26} shows that it is NP-complete to decide whether an integer solution exists, even when a
fractional one, with values $\frac13$ and $\frac23$, is given. Garbe, Hancock, Hladk\'y and Sharifzadeh~\cite{GHHS23} developed a limit theory of Latin squares; they write (Remark~3.4) that they do not think that there is a sensible notion of a random Latin square associated with a limit object.
The spread distributions used for threshold problems, see Jain and Pham~\cite{JP24}, bound the marginals from above up to a constant. The analogous question for one random Hamilton cycle in a sparse digraph is treated in~\cite{Vin26}.

We have not found Theorems~\ref{thm:latin}, \ref{thm:onefact}, \ref{thm:hamilton} or~\ref{thm:ball}, nor the exact marginals in Theorem~\ref{thm:entropy}, in the literature; nor have we found a published question which they answer.

\subsection{Conventions}
Graphs are finite and simple. We write $x=a\pm b$ for $\abs{x-a}\le b$. A pair $\{u,v\}$ is written $uv$. For a function $f$ on a set and a subset $T$, $f(T)$ is the sum of $f$ over $T$. ``For $n$ large'' means: for $n$ larger than a number that depends only on the constants fixed before.

\section{The idea of the proof}\label{sec:idea}

\subsection{An approximate result is enough}\label{ss:approx}
Suppose that for \emph{every} tristochastic array $Y$ close to $w$ we can build a random Latin square whose marginals are $Y$ up to a small relative error. Then $w$ itself is realizable. If it were not, a linear form
$\lambda$ would separate $w$ from all Latin squares. Start from an array $Y$ obtained by moving $w$ as far as possible in the direction favourable to
$\lambda$. The construction for $Y$ has an error smaller than this move, so it still lies on the favourable side of $w$, a contradiction. This is Lemma~\ref{lem:approx}.

\subsection{One symbol after the other}\label{ss:steps}
The cells which contain a given symbol form a permutation (row $\mapsto$ column), and a Latin square is a sequence of $n$ permutations which use every cell exactly once. We put the symbols in a random order and choose their permutations one after the other (Figure~\ref{fig:steps}).

Suppose that the symbols of ranks $0,\dots,k-1$ have been placed. The cell $(x,u)$ is \emph{free} if it is still empty. If everything went ideally, the probability that $(x,u)$ is free would be $A_k(x,u)=\sum_{j\ge k}Y(x,u,j)$, the total weight of the symbols which are still to come. So the symbol of rank $k$ should now be put into a
free cell $(x,u)$ with conditional probability
\[
\zeta(x,u)=\frac{Y(x,u,k)}{A_k(x,u)} .
\]
The sums of $\zeta$ over the free cells of a row or of a column are close to $1$, but not equal to $1$. We correct $\zeta$ by a small matrix so that all these sums are exactly $1$. The result $X$ is doubly stochastic, and by Birkhoff's theorem there is a random permutation $\tau$ with $\Prob(\tau(x)=u)=X(x,u)$ \emph{exactly}. We place the symbol according to $\tau$, and continue.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.5cm,y=0.5cm]
\begin{scope}
\draw[gray!60,step=1] (0,0) grid (5,5); \draw[thick] (0,0) rectangle (5,5);
\foreach \x/\y/\s in {0/4/1,1/3/1,2/2/1,3/1/1,4/0/1,1/4/2,2/3/2,0/2/2,4/1/2,3/0/2}
  {\fill[blue!12] (\x,\y) rectangle (\x+1,\y+1); \node at (\x+.5,\y+.5) {\small\s};}
\node at (2.5,-0.8) {\small two symbols placed};
\end{scope}
\draw[->,>=stealth,thick] (5.6,2.5)--(7.4,2.5) node[midway,above] {\small $X$};
\begin{scope}[shift={(8,0)}]
\foreach \x/\y/\o in {2/4/30,3/4/12,4/4/20,0/3/15,3/3/35,4/3/12,1/2/28,3/2/12,4/2/25,0/1/30,1/1/15,2/1/15,0/0/20,1/0/20,2/0/22}
  \fill[orange!\o!white] (\x,\y) rectangle (\x+1,\y+1);
\draw[gray!60,step=1] (0,0) grid (5,5); \draw[thick] (0,0) rectangle (5,5);
\node at (2.5,-0.8) {\small free cells, line sums $1$};
\end{scope}
\draw[->,>=stealth,thick] (13.6,2.5)--(15.4,2.5) node[midway,above] {\small draw $\tau$};
\begin{scope}[shift={(16,0)}]
\draw[gray!60,step=1] (0,0) grid (5,5);
\foreach \x/\y/\s in {0/4/1,1/3/1,2/2/1,3/1/1,4/0/1,1/4/2,2/3/2,0/2/2,4/1/2,3/0/2}
  {\fill[blue!12] (\x,\y) rectangle (\x+1,\y+1); \node at (\x+.5,\y+.5) {\small\s};}
\foreach \x/\y in {2/4,3/3,4/2,0/1,1/0}
  {\fill[orange!35] (\x,\y) rectangle (\x+1,\y+1); \node at (\x+.5,\y+.5) {\small3};}
\draw[thick] (0,0) rectangle (5,5);
\node at (2.5,-0.8) {\small third symbol placed};
\end{scope}
\end{tikzpicture}
\caption{One step of the construction, for $n=5$.}\label{fig:steps}
\end{figure}

We know nothing about the correlations between the values of $\tau$ in different rows. The point is that we do not need to. Only three kinds of quantities matter: the row sums and the column sums of $\zeta$, for the present and for all future symbols, and the number of free cells which two given rows have in common. In one step a row loses one free cell, a column loses one, and a pair of rows loses at most two common free columns, whatever the
correlations. So each of these quantities changes very little in one step, and its conditional mean is almost constant. An exponential supermartingale shows that with high probability all of them stay close to their ideal values.

\subsection{The last symbols}\label{ss:names}
The correction becomes impossible when too few cells are free, so we stop when $q\approx\eps n$ symbols are left, where $\eps$ is a small constant. The free cells then form a $q$-regular bipartite graph between rows and columns, and
each of the $q$ last permutations is drawn from the matrix which is constant on the free cells. In this way a free cell receives each of the last symbols with the same probability $1/q$. These probabilities have nothing to do with $Y$. But the order of the symbols is random: a given symbol is among the last ones with probability $q/n\approx\eps$, a cell is free at that time with probability about $\eps$, and so the last symbols contribute only about
\[
\eps\cdot\eps\cdot\frac1{\eps n}=\frac\eps n
\]
to $\Prob(L(x,u)=c)$. This is where the lower bound on the entries is used: if $\eps$ is small compared with $c$, the contribution is a small fraction of $Y\ge c/(2n)$.

\subsection{Entropy}
At each step the marginals of $\tau$ are prescribed, but not its distribution. We may choose the distribution with the largest entropy. By van der Waerden's inequality for permanents, this entropy is at least that of $n$ independent choices with the same marginals, minus $n$. Summing over the steps we get a loss of $n^2$; another loss of $n^2$ comes from the fact that the cells fill up,
because $\int_0^1\log t\,dt=-1$. This gives Theorem~\ref{thm:entropy}(ii).

\section{Latin squares: proof of Theorem~\ref{thm:latin}}\label{sec:latin}

\subsection{From approximate to exact marginals}
Let $E$ be a finite set, $\obj\subset\R^E$ a finite set of points (Latin squares, one-factorizations, \dots), $Z\subset\R^E$ a linear subspace, and $u$ a point with $\obj\subset u+Z$.

\begin{lemma}\label{lem:approx}
Let $w\in u+Z$ with $w_e>0$ for all $e$, and let $0<\delta\le\frac12$. Suppose that for every $Y\in u+Z$ with $\abs{Y-w}\le\delta w$ (entry by entry) there is a probability distribution $\pi_Y$ on $\obj$ whose mean $p(Y)$ satisfies
$\abs{p(Y)-Y}\le\frac\delta2Y$. Then $w$ is the mean of a limit of mixtures of the distributions $\pi_Y$.
\end{lemma}

\begin{proof}
If $Z=\{0\}$ there is nothing to prove. Otherwise give $Z$ the norm $\norm F=\max_e\abs{F_e}/w_e$. Let $\lambda$ be a nonzero linear form on $Z$, let $\norm\lambda'$ be its dual norm, and choose $F\in Z$ with $\norm F=1$ and $\lambda(F)=\norm\lambda'$. Put
$Y=w+\delta F$. Then $p(Y)-Y\in Z$, and $\abs{p(Y)-Y}\le\frac\delta2Y\le\frac\delta2(1+\delta)w$. Therefore
\[
\lambda\bigl(p(Y)-w\bigr)=\delta\norm\lambda'+\lambda\bigl(p(Y)-Y\bigr)\ge\Bigl(\delta-\frac\delta2(1+\delta)\Bigr)\norm\lambda'>0 .
\]
So no linear form separates $0$ from the closed convex hull of the points $p(Y)-w$, which consequently contains $0$. Hence $w$ is a limit of means of mixtures of the $\pi_Y$. Since $\obj$ is finite, these mixtures have a convergent subsequence.
\end{proof}

\begin{proposition}\label{prop:latin}
Let $0<a\le\frac12$ and $0<\eps\le\frac a{100}$. There are $\kappa>0$ and $n_0$ such that for $n\ge n_0$ and every tristochastic array $Y$ of order $n$ with
$\frac an\le Y\le\frac\kappa{\log n}$ there is a random Latin square whose array of probabilities $p$ satisfies $\abs{p-Y}\le\frac{2\eps}a\,Y$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:latin}]
We may suppose $c\le1$, since the average entry is $\frac1n$. Let $a=\frac c2$, $\eps=\frac a{100}$ and $\delta=\frac{4\eps}a=\frac1{25}$, let $\kappa_1$ be the constant of the proposition for $(a,\eps)$, and let $\kappa=\frac{\kappa_1}2$. If $w$ is as in the theorem and $Y$ is tristochastic with $\abs{Y-w}\le\delta w$, then $\frac an\le Y\le\frac{\kappa_1}{\log n}$. The proposition gives the hypothesis of Lemma~\ref{lem:approx}, where $\obj$ is the set of Latin squares and $Z$ is the space of arrays with
all line sums zero. So $w$ is realizable.
\end{proof}

The rest of this section proves Proposition~\ref{prop:latin}.

\subsection{Constants and notation}\label{ss:const}
Let
\begin{gather*}
q=\lceil\eps n\rceil,\quad m=n-q,\quad s=\eps a,\quad K=\frac{54}{\eps s^2},\quad\varphi=\frac{s^2}{100},\quad\theta=\frac{\varphi\eps s^2}{18\,\mathrm e^K},\\
\Lambda=\frac{8\log n}\theta,\qquad\omega=\frac\kappa{\log n}\quad\text{with}\quad\kappa=\frac{\theta^2s^3}{256}.
\end{gather*}
For $\eps=\frac a{100}$ these are the constants of the formal proof. All of them except $q,m,\Lambda,\omega$ depend only on $a$ and $\eps$. (The constant $\kappa$ is extremely small, and $n_0$ is extremely large: $K$ is of order $\eps^{-3}a^{-2}$ and $\theta$ contains $\mathrm e^{-K}$.)

Fix an order of the symbols; it will be random, but it does not matter until \S\ref{ss:marg}. We call the symbol of rank $k\in\{0,\dots,n-1\}$ simply $k$, and we write $Y(x,u,k)$ for the entry in row $x$, column $u$ and symbol $k$. For $0\le k\le n$ let
\[
A_k(x,u)=\sum_{j\ge k}Y(x,u,j).
\]
So $A_0=1$. For $k\le m$ at least $q$ terms remain, and $s\le A_k\le1$. Suppose that the permutations $\tau_0,\dots,\tau_{k-1}$ of the first $k$ symbols have been chosen, using different cells. A cell $(x,u)$ is \emph{free at time $k$} if $\tau_j(x)\ne u$ for all $j<k$. Every row and every column has $n-k$ free cells. Put
\[
h_k(x,u)=\frac{1}{A_k(x,u)}\ \text{ if $(x,u)$ is free at time $k$,}\qquad h_k(x,u)=0\ \text{ otherwise.}
\]
For $k\le m$ we have $0\le h_k\le\frac1s$, and $h_k\ge1$ on free cells. We follow the quantities
\begin{gather*}
S_k(x,c)=\sum_uY(x,u,c)h_k(x,u),\qquad S'_k(u,c)=\sum_xY(x,u,c)h_k(x,u),\\
T_k(x,x')=\sum_uh_k(x,u)h_k(x',u),
\end{gather*}
for all rows $x\ne x'$, columns $u$ and symbols $c$. At time $0$ they are equal to $1$, $1$ and $n$. The deviations which we allow grow slowly with time:
\[
E_k=\theta\Bigl(1+\frac Kn\Bigr)^k\le\theta\mathrm e^K,\qquad\varphi_k=\frac{18E_k}{\eps s^2}\le\varphi .
\]
The state at time $k\le m$ is \emph{good} if $\abs{S_k-1}\le E_k$ and $\abs{S'_k-1}\le E_k$ for all $x,u,c$, and $T_k(x,x')\ge\frac n2$ for all $x\ne x'$. In a good state $S_k,S_k'\le\frac32$, because $E_k\le\frac{\varphi}{18}$.

\subsection{Exact correction of the line sums}

\begin{lemma}\label{lem:correction}
Let $D$ be a set of cells of an $n\times n$ array such that any two rows, equal or not, have at least $\alpha n$ columns in common (a column $u$ is common to $x$ and $x'$ if $(x,u),(x',u)\in D$), and every column contains at least $\delta n$ cells of $D$. Let $b,b'\in[-t,t]^n$ with $\sum_xb_x=\sum_ub'_u$. There is a matrix $f$, zero outside $D$, with row sums $b_x$ and column sums $b'_u$, such that $\abs f\le\frac{9t}{\delta\alpha n}$.
\end{lemma}

\begin{proof}
For a row $x$ and a column $y$ let $N(x,y)$ be the number of pairs (column $u$, row $v$) with $(x,u),(v,u),(v,y)\in D$. There are at least $\delta n$ choices of $v$ and then $\alpha n$ choices of $u$, so $N(x,y)\ge\delta\alpha n^2$. Let $\beta=\sum_xb_x$ and $M(x,y)=\frac{b_x+b'_y}n-\frac{\beta}{n^2}$. Then $M$ has row sums $b_x$ and column sums $b'_y$, and $\abs M\le\frac{3t}n$. For each $(x,y)$ divide $M(x,y)$ equally among the $N(x,y)$ paths $x,u,v,y$, and on each path add this
share to the cell $(x,u)$, subtract it from $(v,u)$ and add it to $(v,y)$. The contributions cancel in the row $v$ and in the column $u$, so the resulting matrix $f$ has the required sums. A given cell is the first cell of at most $n^2$ pairs (path, $(x,y)$), and similarly the second or the third. So $\abs f\le3\cdot n^2\cdot\frac{3t}n\cdot\frac1{\delta\alpha n^2}$.
\end{proof}

\subsection{One step}\label{ss:draw}
Let $k<m$, suppose that the state at time $k$ is good, and let $n$ be large, so that $\omega\le\frac s2$. Put $\zeta(x,u)=Y(x,u,k)\,h_k(x,u)$. This matrix has row sums $S_k(x,k)$ and column sums $S'_k(u,k)$, and $0\le\zeta\le\frac\omega s\le\frac12$. Let $D$ be the set of free cells. Two different rows have at least $s^2T_k(x,x')\ge\frac{s^2}2n$ common free columns, because each of them contributes at most $s^{-2}$ to $T_k$. A row or a column has
$n-k\ge\eps n\ge\frac{s^2}2n$ free cells. Lemma~\ref{lem:correction}, with $\alpha=\frac{s^2}2$, $\delta=\eps$ and $t=E_k$, gives a matrix $f$, zero outside the free cells, such that all line sums of
\[
X=\zeta+f
\]
are equal to $1$, and $\abs f\le\frac{18E_k}{\eps s^2n}=\frac{\varphi_k}n$. On a free cell $\zeta\ge\frac an\ge\frac{\varphi_k}n$. So $X\ge0$, and $X$ is doubly stochastic. By Birkhoff's theorem there is a random permutation $\tau$ with $\Prob(\tau(x)=u)=X(x,u)$ for all $x,u$, and it uses only free cells. We let $\tau_k$ have such a distribution, conditionally on the past. Then, since $A_{k+1}=A_k(1-\zeta)$ on the free cells,
\begin{equation}\label{eq:update}
h_{k+1}(x,u)=\frac{h_k(x,u)}{1-\zeta(x,u)}\,\1[\tau_k(x)\ne u] .
\end{equation}

Let $\E_k$ and $\Prob_k$ denote conditional expectation and probability given the past up to time $k$. The only probabilistic inequality that we need is the following: if $\abs X\le1$, then $\mathrm e^X\le1+X+X^2$, hence
\begin{equation}\label{eq:exp}
\E\mathrm e^X\le\exp(\E X+\E X^2).
\end{equation}

\begin{lemma}[Rows and columns]\label{lem:rows}
In a good state at time $k<m$, for every row $x$, every symbol $c$ and each sign $\pm$, the quantity
\begin{gather*}
R^{\pm}_k(x,c)=\exp\Bigl(\Lambda\bigl(\pm(S_k(x,c)-1)-E_k\bigr)+\Lambda^2V_k(x,c)\Bigr),\\
V_k(x,c)=\frac{10}{s^3}\sum_uA_k(x,u)Y(x,u,c)^2+\frac{6\varphi\omega(n-k)}{sn},
\end{gather*}
satisfies $\E_kR^\pm_{k+1}(x,c)\le R^\pm_k(x,c)$. The same holds for the quantities defined with the columns.
\end{lemma}

\begin{proof}
Let $g(u)=\frac{Y(x,u,c)h_k(x,u)}{1-\zeta(x,u)}$ and $\tau=\tau_k$. By \eqref{eq:update}, $S_{k+1}(x,c)=\sum_ug(u)-g(\tau(x))$, while $S_k(x,c)=\sum_ug(u)(1-\zeta(x,u))$. So
\[
\Delta:=S_{k+1}(x,c)-S_k(x,c)=\sum_u\zeta(x,u)g(u)-g(\tau(x)).
\]
We have $0\le g\le\frac{2\omega}s$, $\sum_ug\le2S_k(x,c)\le3$ and $\sum_u\zeta(x,u)\le\frac32$. Hence $\abs\Delta\le\frac{3\omega}s$, and $\Lambda\abs\Delta\le\frac{24\kappa}{\theta s}\le1$. Since $\tau(x)=u$ has probability $\zeta(x,u)+f(x,u)$,
\[
\abs{\E_k\Delta}=\Bigl|\sum_uf(x,u)g(u)\Bigr|\le\frac{3\varphi_k}n .
\]
As $\Delta$ is a difference of two nonnegative numbers, $\Delta^2\le(\sum\zeta g)^2+g(\tau(x))^2$, and with the Cauchy--Schwarz inequality
\begin{align*}
\E_k\Delta^2&\le\frac32\sum_u\zeta g^2+\sum_u(\zeta+f)g^2\le\frac52\sum_u\zeta(x,u)g(u)^2+\frac{\varphi}n\cdot\frac{2\omega}s\cdot3\\
&\le\frac{10}{s^3}\sum_uY(x,u,k)Y(x,u,c)^2+\frac{6\varphi\omega}{sn}.
\end{align*}
The last expression is $V_k(x,c)-V_{k+1}(x,c)$. Moreover $E_{k+1}-E_k=\frac{KE_k}n=\frac{3\varphi_k}n$. Now \eqref{eq:exp}, applied to $\pm\Lambda\Delta$, gives the claim. For the columns, replace $\tau(x)$ by $\tau^{-1}(u)$; again $\Prob_k(\tau^{-1}(u)=x)=X(x,u)$.
\end{proof}

\begin{lemma}[Common free columns]\label{lem:codeg}
Let $\eta=\frac\Lambda n\bigl(\frac{4\omega}{s^4}+\frac{8\varphi}{s^2}\bigr)+\frac{144\Lambda^2}{s^4n^2}$. If $n$ is large, then in a good state at time $k<m$, for all rows $x\ne x'$, the quantity $Q_k(x,x')=\exp\bigl(\Lambda(\frac12-\frac{T_k(x,x')}n)+(n-k)\eta\bigr)$ satisfies $\E_kQ_{k+1}(x,x')\le Q_k(x,x')$.
\end{lemma}

\begin{proof}
Write $\zeta,\zeta'$ and $f,f'$ for the rows $x$ and $x'$ of $\zeta$ and $f$, and let $G=\frac{h_k(x,\cdot)h_k(x',\cdot)}{(1-\zeta)(1-\zeta')}\le\frac4{s^2}$. Since $\tau(x)\ne\tau(x')$, \eqref{eq:update} gives
\[
T_{k+1}-T_k=\sum_uG(\zeta+\zeta'-\zeta\zeta')-G(\tau(x))-G(\tau(x')).
\]
The sum is between $0$ and $\frac4{s^2}\cdot3$, so $\abs{T_{k+1}-T_k}\le\frac{12}{s^2}$. Taking the expectation,
\[
\E_k(T_{k+1}-T_k)=-\sum_uG\zeta\zeta'-\sum_uG(f+f')\ge-\frac{4\omega}{s^4}-\frac{8\varphi}{s^2},
\]
because $\sum_uY(x,u,k)Y(x',u,k)\le\omega$. Apply \eqref{eq:exp} to $-\frac\Lambda n(T_{k+1}-T_k)$, which is at most $1$ in absolute value for $n$ large.
\end{proof}

\subsection{The process stays good}
Let $\Phi_k$ be the sum of all the quantities $R^\pm_k(x,c)$, of the corresponding quantities for the columns, and of $Q_k(x,x')$ for $x\ne x'$. There are at most $5n^2$ of them.

\begin{itemize}
\item \emph{If $\Phi_k\le1$, then the state is good.} All exponents are then nonpositive. Since $V_k\ge0$ and $\eta\ge0$, this gives $\pm(S_k-1)\le E_k$, the same for the columns, and $T_k\ge\frac n2$.
\item \emph{At the start $\Phi_0\le5n^{-2}$.} Indeed $S_0=1$ and $E_0=\theta$, and $V_0\le\frac{10\omega}{s^3}+\frac{6\varphi\omega}s\le\frac{16\omega}{s^3}$. By the choice of $\kappa$ we have $\Lambda\cdot\frac{16\omega}{s^3}=\frac\theta2$. So the exponents for rows and columns are at most $-\Lambda\theta+\frac{\Lambda\theta}2=-4\log n$. Moreover $T_0=n$, and $n\eta\le\frac\Lambda4$ for $n$ large, since $\frac{8\varphi}{s^2}=\frac8{100}$ and $\omega\to0$. So the last exponents are at most $-\frac\Lambda4\le-4\log n$.
\end{itemize}

We now define the random process for all times. As long as the state is good and $k<m$, we choose $\tau_k$ as in \S\ref{ss:draw}. If for the first time the state is not good at some time $k\leq m$, or if $k=m$, then from this time on we choose $\tau_k$ according to the matrix
\begin{equation}\label{eq:uniform}
X(x,u)=\frac1{n-k}\,\1[(x,u)\text{ is free at time }k],
\end{equation}
which is doubly stochastic; again Birkhoff's theorem gives such a permutation. At time $n$ all the cells are filled, and we have a random Latin square $L$. Let $\mathcal B$ be the event that a bad state occurs at some time $k\le m$. Up to the first bad time $\Phi$ is a supermartingale, by Lemmas~\ref{lem:rows} and~\ref{lem:codeg}, and $\Phi>1$ at the first bad time. So
\begin{equation}\label{eq:bad}
\Prob(\mathcal B)\le\Phi_0\le5n^{-2}.
\end{equation}

\subsection{The marginals}\label{ss:marg}
Let $X_k$ be the doubly stochastic matrix used at time $k$; it is random, and $\Prob_k(\tau_k(x)=u)=X_k(x,u)$. For a fixed order of the symbols let $p_k=\E X_k$, so that $p_k(x,u)$ is the probability that the symbol of rank $k$ is in the cell $(x,u)$.

\begin{lemma}\label{lem:early}
If $n$ is large, then $\abs{p_k-Y(\cdot,\cdot,k)}\le\frac\eps{10}Y(\cdot,\cdot,k)$ for $k<m$, and
\[
p_k(x,u)=\frac1q\,\Prob\bigl((x,u)\text{ is free at time }m\bigr)\le\frac1q\Bigl(\bigl(1+\tfrac\eps{10}\bigr)A_m(x,u)+5n^{-2}\Bigr)\qquad(k\ge m).
\]
\end{lemma}

\begin{proof}
Fix a cell. Before the first bad time, \eqref{eq:update} gives $\E_kh_{k+1}=h_k\frac{1-X_k}{1-\zeta}=h_k-\frac{h_kf}{1-\zeta}$, and the last term is at most $\frac{2\varphi}{sn}$ in absolute value. So the mean of $h$, stopped at time $k$ or at the first bad time, is $1\pm\frac{2\varphi}s$. Since $h\le\frac1s$, the expectation of $h_k\1[\text{no bad state up to time }k]$ is $1\pm(\frac{2\varphi}s+\frac{5}{sn^2})$, by \eqref{eq:bad}.
Without a bad state, $X_k=Y(\cdot,\cdot,k)h_k+f$ with $\abs f\le\frac\varphi n\le\frac\varphi aY$. In all cases $X_k\le1$. Therefore
\[
\abs{p_k-Y(\cdot,\cdot,k)}\le\Bigl(\frac{2\varphi}s+\frac5{sn^2}+\frac\varphi a\Bigr)Y(\cdot,\cdot,k)+\frac5{n^2}\le\frac\eps{10}Y(\cdot,\cdot,k),
\]
for $n$ large, since $\frac{2\varphi}s=\frac{\eps a}{50}$, $\frac\varphi a=\frac{\eps^2a}{100}$ and $Y\ge\frac an$.

From time $m$ on we use \eqref{eq:uniform}. If a cell is free at time $k\ge m$, it is free at time $k+1$ with conditional probability $1-\frac1{n-k}$, so that its entry $\frac1{n-k}\1[\text{free at time }k]$ in \eqref{eq:uniform} is a martingale. This gives the formula for $k\ge m$. A cell free at time $m$ satisfies $1=A_mh_m$. So it is free at time $m$, without a bad state, with probability at most $A_m(1+\frac{2\varphi}s+\frac5{sn^2})$.
\end{proof}

\begin{proof}[End of the proof of Proposition~\ref{prop:latin}]
Let the order of the symbols be uniformly random, independent of all other choices; then everything above holds conditionally on the order. Consider a cell and a symbol, let $y$ be the corresponding entry of $Y$, and let $r$ be the rank of the symbol. Then $\Prob(r\ge m)=\frac qn$. Given $r\ge m$, each other symbol has a rank $\ge m$ with probability $\frac{q-1}{n-1}\le\frac qn$, so the mean of the entry of $A_m$ in our cell is at most $y+\frac qn$. By Lemma~\ref{lem:early} the
probability $p$ of the symbol in this cell satisfies, for $n$ large,
\begin{align*}
p&\le\Bigl(1+\frac\eps{10}\Bigr)y+\frac1n\Bigl(\bigl(1+\tfrac\eps{10}\bigr)\bigl(y+\tfrac qn\bigr)+5n^{-2}\Bigr)\le\Bigl(1+\frac\eps{10}+\frac{3\eps}{2a}\Bigr)y\le\Bigl(1+\frac{2\eps}a\Bigr)y,\\
p&\ge\Bigl(1-\frac qn\Bigr)\Bigl(1-\frac\eps{10}\Bigr)y\ge\Bigl(1-\frac{2\eps}a\Bigr)y .
\end{align*}
We used $\frac1n\le\frac ya$, $\frac qn\le\eps+\frac1n$ and $a\le\frac12$.
\end{proof}

\section{Latin squares: entropy}\label{sec:entropy}

We prove Theorem~\ref{thm:entropy} and Corollary~\ref{cor:count}. This section has not been verified formally. For a nonnegative matrix or array $X$ we write $\Ent(X)=-\sum X\log X$, with $0\log0=0$.

\subsection{Random permutations with large entropy}

\begin{lemma}\label{lem:perm}
Let $X$ be a doubly stochastic $n\times n$ matrix. There is a random permutation $\tau$ with $\Prob(\tau(x)=u)=X(x,u)$ for all $x,u$ and $\Ent(\tau)\ge\Ent(X)-n$.
\end{lemma}

\begin{proof}
Let $E$ be the support of $X$, and let $\mathcal S$ be the set of the permutations contained in $E$. For a probability distribution $\pi$ on $\mathcal S$ and $\ell\in\R^E$ let
\[
F(\pi,\ell)=\Ent(\pi)+\sum_{\tau\in\mathcal S}\pi(\tau)\sum_x\ell(x,\tau(x))-\sum_EX\ell .
\]
This function is concave and continuous in $\pi$, which varies in a compact convex set, and affine in $\ell$. By Sion's minimax theorem~\cite{Sion58}, $\max_\pi\inf_\ell F=\inf_\ell\max_\pi F$. On the left, the infimum is $-\infty$ unless $\pi$ has the marginals $X$, and such $\pi$ exist by Birkhoff's theorem. So the left side is the maximal entropy that we are looking for. On the right,
$\max_\pi F(\pi,\ell)=\log\per(y)-\sum_EX\log y$, where $y=\mathrm e^\ell$ on $E$ and $y=0$ elsewhere.

It remains to show that $\log\per(y)-\sum_EX\log y\ge\Ent(X)-n$ for every matrix $y$ which is positive exactly on $E$. Every element of $E$ lies in a permutation contained in $E$, by Birkhoff's theorem for $X$. So by a theorem of Sinkhorn and Knopp~\cite{SK67} there are positive numbers $\alpha_x,\beta_u$ such that $B=(\alpha_xy(x,u)\beta_u)$ is doubly stochastic. Replacing $y$ by $B$ does not change the left side,
since the line sums of $X$ are $1$. Now $\per(B)\ge\frac{n!}{n^n}\ge\mathrm e^{-n}$ by van der Waerden's inequality, proved by Egorychev~\cite{Ego81} and Falikman~\cite{Fal81}, and $-\sum X\log B\ge-\sum X\log X$ by the nonnegativity of the relative entropy in each row.
\end{proof}

\subsection{The lower bound}
In the construction of Section~\ref{sec:latin} we only used the marginals of the permutations $\tau_k$. So we may choose each $\tau_k$, conditionally on the past, as in Lemma~\ref{lem:perm}.

\begin{proposition}\label{prop:entropy}
In Proposition~\ref{prop:latin} the random Latin square $L$ can be chosen such that moreover
\[
\Ent(L)\ge-\sum p\log Y-\bigl(2+\eta_1\bigr)n^2,\qquad\eta_1=2\eps\log\frac{\mathrm e}{a\eps} .
\]
\end{proposition}

\begin{proof}
Conditioning does not increase the entropy, so it is enough to bound $\Ent(L)$ for a fixed order of the symbols, and then to take the average over the order; $p$ is the average of the corresponding arrays $(p_k)$. By the chain rule and Lemma~\ref{lem:perm}, $\Ent(L)\ge\sum_k\E\Ent(X_k)-n^2$. We write $Y_k=Y(\cdot,\cdot,k)$ and claim that
\begin{equation}\label{eq:entclaim}
\sum_k\E\Ent(X_k)\ge-\sum_k\sum_{x,u}p_k\log Y_k-(1+\eta_1)n^2 .
\end{equation}

\emph{Early symbols, $k<m$.} Without a bad state up to time $k$, on the free cells $X_k\le(1+\frac\varphi a)\frac{Y_k}{A_k}$, so
\[
\Ent(X_k)\ge-\sum X_k\log Y_k+\sum X_k\log A_k-\frac\varphi an .
\]
After a bad state we use $\Ent(X_k)\ge0\ge-\sum X_k\log Y_k-n\log\frac na$. Since $\log A_k\le0$ and $\E X_k=p_k\le(1+\frac\eps{10})Y_k$, we get
\[
\sum_{k<m}\E\Ent(X_k)\ge-\sum_{k<m}\sum p_k\log Y_k+\Bigl(1+\frac\eps{10}\Bigr)\sum_{x,u}\sum_{k<m}Y_k\log A_k-\frac\varphi an^2-5\log\frac na .
\]
For a given cell the intervals $[A_{k+1},A_k]$ are disjoint, contained in $[0,1]$, and have lengths $Y_k$. As $\log$ is increasing, $\sum_{k<m}Y_k\log A_k\ge\int_0^1\log t\,dt=-1$. So the second sum is at least $-(1+\frac\eps{10})n^2$.

\emph{Last symbols, $k\ge m$.} By \eqref{eq:uniform}, $\Ent(X_k)=n\log(n-k)$, and $\sum_{k\ge m}\Ent(X_k)=n\log q!\ge nq\log\frac q{\mathrm e}$. On the other hand $-\sum p_k\log Y_k\le n\log\frac na$ for each $k$. Hence
\[
\sum_{k\ge m}\E\Ent(X_k)\ge-\sum_{k\ge m}\sum p_k\log Y_k-nq\log\frac{\mathrm en}{aq},\qquad nq\log\frac{\mathrm en}{aq}\le\Bigl(\eps+\frac1n\Bigr)n^2\log\frac{\mathrm e}{a\eps} .
\]
Adding up, and using $\frac\eps{10}+\frac\varphi a\le\frac\eps5$, we obtain \eqref{eq:entclaim} for $n$ large.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:entropy}, \textup{(i)} and \textup{(ii)}]
We may suppose $c\le1$. Let $a=\frac c2$, let $\eps\le\frac a{100}$ be small, to be chosen depending on $c$ and $\eta$, and let $\delta=\frac{4\eps}a\le\frac12$. As in the proof of Theorem~\ref{thm:latin}, $w$ is the mean of a limit $\nu$ of mixtures of the distributions $\pi_Y$ of Proposition~\ref{prop:entropy}, with $\abs{Y-w}\le\delta w$. For a distribution $\pi$ on the Latin squares let
\[
\mathcal D(\pi)=\sum_L\pi(L)\log\pi(L)-\sum_L\pi(L)\sum_{i,j}\log w_{i,j,L(i,j)} .
\]
This is a convex and continuous function of $\pi$. If $\pi$ has marginals $p$, then $\mathcal D(\pi)=-\Ent(\pi)-\sum p\log w$. For $\pi=\pi_Y$ the proposition gives
\[
\mathcal D(\pi_Y)\le\sum p\log\frac Yw+(2+\eta_1)n^2\le(\delta+2+\eta_1)n^2 .
\]
So $\mathcal D(\nu)\le(2+\delta+\eta_1)n^2$. As $\nu$ has marginals $w$, this says that $\Ent(\nu)\ge\Ent(w)-(2+\delta+\eta_1)n^2$. We choose $\eps$ such that $\delta+\eta_1\le\eta$.
\end{proof}

\subsection{The upper bound and the concentration}

\begin{lemma}\label{lem:upper}
Let $L$ be a random Latin square with array of probabilities $p$, and let $r$ be a nonnegative array which is positive where $p$ is positive and satisfies $\sum_ur(x,u,c)\le1$ for every row $x$ and symbol $c$. Then
\[
\Ent(L)\le-\sum p\log r+\sum p\,g(r),\qquad g(z)=\int_0^1\!\!\int_0^1\log(z+st)\,ds\,dt .
\]
For $0\le z\le1$ we have $g(z)\le-2+4\sqrt z$ and $g(z)\le1$.
\end{lemma}

\begin{proof}
This is Radhakrishnan's entropy proof of Br\`egman's theorem~\cite{Rad97}, in the form used by Linial and Luria~\cite{LL13}; for $r=p$ the result is in substance \cite[(7.3)--(7.3a)]{TG26}. Let $\sigma_c(x)$ be the column of the symbol $c$ in row $x$. Give the symbols and the rows independent uniform labels $t_c,s_x\in[0,1]$, independent of $L$, and reveal the values $\sigma_c(x)$ in decreasing order of $t_c$, and for given $c$ in decreasing order of $s_x$. When $\sigma_c(x)$ is revealed, let $\mathcal A$ be the set of the columns $u$ such that no symbol already
treated is in the cell $(x,u)$ and $c$ is not yet known to be in the column $u$. Then $\sigma_c(x)\in\mathcal A$, and $\mathcal A$ is determined by the past. By the nonnegativity of the relative entropy, the conditional entropy of $\sigma_c(x)$ given the past and the labels is at most the mean of $-\log r(x,\sigma_c(x),c)+\log\sum_{u\in\mathcal A}r(x,u,c)$. Now fix $L$ and the labels $t=t_c$ and $s=s_x$. A column $u\ne\sigma_c(x)$ is in $\mathcal A$ if and only if the symbol $L(x,u)$ has a label smaller than $t$ and the row which contains $c$ in the column $u$ has a label smaller than
$s$. This has probability $st$. By Jensen's inequality the mean of the last logarithm is at most $\log(r(x,\sigma_c(x),c)+st)$. Integrate over $s$ and $t$, and sum over $x$ and $c$.

Finally $\int\!\!\int\log(st)=-2$ and $\log(1+\frac z{st})\le\sqrt{\frac z{st}}$, whose integral is $4\sqrt z$; and $z+st\le2$.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:entropy}]
Let $\omega_n=\frac\kappa{\log n}$. The lemma with $r=p=w$ gives $\Ent(L)\le\Ent(w)-(2-4\sqrt{\omega_n})n^2$, which proves the last statement of the theorem.

For (iii) we may suppose $\eta\le1$. Let $\nu$ be a distribution with marginals $w$ and $\Ent(\nu)\ge\Ent(w)-(2+\eta')n^2$, where $\eta'=\frac{\eta^3}3$; we apply (ii) with $\eta'$ in place of $\eta$. For each Latin square for which the property in (iii) fails, choose sets $I,J,K$ and a sign for which it fails. This divides the Latin squares into at most $2\cdot8^n+1$ classes: one for each choice of $(I,J,K)$ and of the sign, and the class of the squares with the property.
Let $\alpha_i>0$ be the probability of the class $i$ under $\nu$, $\nu_i$ the conditional distribution and $p_i$ its array of probabilities. Then $\sum_i\alpha_ip_i=w$ and
\begin{equation}\label{eq:classes}
\Ent(\nu)\le\log(2\cdot8^n+1)+\sum_i\alpha_i\Ent(\nu_i).
\end{equation}
Let $\varkappa_i=\sum p_i\log\frac{p_i}w=\sum(p_i\log\frac{p_i}w-p_i+w)$. The terms of the second sum are nonnegative. Let $P_i$ be the sum of the entries of $p_i$ which are larger than $\sqrt{\omega_n}$. For these entries $\log\frac{p_i}w\ge\frac12\log\frac1{\omega_n}$, so $\varkappa_i\ge P_i(\frac12\log\frac1{\omega_n}-1)\ge6P_i$ for $n$ large. Lemma~\ref{lem:upper} with $r=p=p_i$ gives
\[
\Ent(\nu_i)\le-\sum p_i\log p_i-2n^2+4\omega_n^{1/4}n^2+3P_i\le-\sum p_i\log w-\frac{\varkappa_i}2-(2-4\omega_n^{1/4})n^2 .
\]
Insert this into \eqref{eq:classes}. Since $\sum\alpha_ip_i=w$, comparison with the lower bound for $\Ent(\nu)$ yields
\[
\sum_i\alpha_i\varkappa_i\le2\bigl(\eta'+4\omega_n^{1/4}+\tfrac3n\bigr)n^2 .
\]
In a class where the property fails, $p_i$ and $w$ differ by more than $\eta n^2$ on a set $I\times J\times K$, and Pinsker's inequality, for the probability measures $p_i/n^2$ and $w/n^2$, gives $\varkappa_i\ge2\eta^2n^2$. So these classes have total probability at most $(\eta'+4\omega_n^{1/4}+\frac3n)/\eta^2\le\eta$ for $n$ large.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:count}]
(a) Let $\mathcal Z$ be the sum, and let $w(L)$ be its term for $L$. For every distribution $\nu$ on the Latin squares $\log\mathcal Z\ge\Ent(\nu)+\sum_L\nu(L)\log w(L)$, by Jensen's inequality, with equality for $\nu(L)=w(L)/\mathcal Z$. The distribution of Theorem~\ref{thm:entropy} gives the lower bound $\Ent(w)-(2+\eta)n^2+\sum w\log w=-(2+\eta)n^2$. For the distribution which gives equality, Lemma~\ref{lem:upper} with $r=w$ gives the upper bound $\sum p\,g(w)\le-(2-4\sqrt{\omega_n})n^2$.

(b) Let $\nu$ be as in Theorem~\ref{thm:entropy}, for a small $\eta''\le\eta$ in place of $\eta$. Let $\nu_1$, $\nu_2$ be the conditional distributions given that (iii) holds, respectively fails, $p_1,p_2$ their arrays of probabilities, and $\alpha\le\eta''$ the probability of failure. Then $\Ent(\nu)\le\log2+(1-\alpha)\Ent(\nu_1)+\alpha\Ent(\nu_2)$, and $\Ent(\nu_2)\le-\sum p_2\log w-(2-4\sqrt{\omega_n})n^2$ by Lemma~\ref{lem:upper} with $r=w$. As $w=(1-\alpha)p_1+\alpha p_2$, it follows that
$\Ent(\nu_1)\ge-\sum p_1\log w-(2+3\eta'')n^2$ for $n$ large. Finally $\sum p_1=\sum w$ and $\abs{\log(nw)}\le C'$, with $C'=\log\frac{\max(C,1)}{\min(c,1)}$, so
\[
-\sum p_1\log w=\Ent(w)-\sum(p_1-w)\log(nw)\ge\Ent(w)-C'\sum\abs{p_1-w}\ge\Ent(w)-4\eta''C'n^2 ,
\]
because $p_1-w=\frac{\alpha}{1-\alpha}(w-p_2)$. Take $\eta''$ with $(3+4C')\eta''\le\eta$. A distribution of entropy $h$ has at least $\mathrm e^h$ values.
\end{proof}

\section{The elementary version near the constant array}\label{sec:ball}

We prove Theorem~\ref{thm:ball}. In the setting of Lemma~\ref{lem:approx}, regard $\lambda\in\R^E$ as the linear form $\lambda(x)=\sum_e\lambda_ex_e$, let $Z^\perp$ be the set of the $g\in\R^E$ with $g(x)=0$ on $Z$, and put $\norm\lambda_*=\min_{g\in Z^\perp}\sum_e\abs{\lambda_e-g_e}$.

\begin{lemma}[Duality]\label{lem:dual}
If $\max_{\obj}\lambda\ge\lambda(u)+\varrho\,\norm\lambda_*$ for every $\lambda\in\R^E$, then $u+F\in\conv\obj$ for every $F\in Z$ with $\max_e\abs{F_e}\le\varrho$.
\end{lemma}

\begin{proof}
Otherwise some $\lambda$ strictly separates $u+F$ from $\conv\obj$, so that $\lambda(u)+\lambda(F)>\lambda(u)+\varrho\norm\lambda_*$. But $\lambda(F)=(\lambda-g)(F)\le\varrho\sum_e\abs{\lambda_e-g_e}$ for $g\in Z^\perp$, hence $\lambda(F)\le\varrho\norm\lambda_*$.
\end{proof}

\subsection{Random names and independent switches}
Let $G$ be a group acting transitively on $E$. Suppose that the objects are subsets of $E$ of the same size, permuted by $G$, and let $u$ be the constant vector $\abs L/\abs E$. Suppose that an object $L$ contains disjoint subsets
$T_1,\dots,T_q$, and that replacing $T_i$ by another set $T_i'$, for any set of indices $i$, always gives an object. Let $\sigma\in G$ be uniformly random. Then for every $\lambda\in\R^E$
\begin{equation}\label{eq:gain}
\max_{\obj}\lambda\ \ge\ \lambda(u)+\frac12\sum_{i=1}^q\E\bigl|\lambda(\sigma T_i)-\lambda(\sigma T_i')\bigr| .
\end{equation}
Indeed, for each of the $2^q$ fixed choices the image under $\sigma$ of the corresponding object has mean $u$, because $G$ is transitive. For each $\sigma$, the best choice exceeds the average over all choices by $\frac12\sum_i\abs{\lambda(\sigma T_i)-\lambda(\sigma T'_i)}$.

\begin{proof}[Proof of Theorem~\ref{thm:ball}\textup{(a)}]
Here $E=[n]^3$, $G$ is the product of the symmetric groups of the rows, columns and symbols, $u=\frac1n$, and $Z$ is the space of arrays with all line sums zero. A function of only two of the three indices belongs to $Z^\perp$. Take a Latin square of order $n/2$ and replace each cell by a $2\times2$ Latin square, using two new symbols for each old one. We obtain a Latin square which is the union of $q=n^2/4$ disjoint $2\times2$ subsquares, in which
the two symbols can be exchanged independently. After the renaming $\sigma$, the difference in \eqref{eq:gain} is, up to sign,
\[
D(i,i';j,j';k,k')=\sum_{\epsilon\in\{0,1\}^3}(-1)^{\abs\epsilon}\lambda(\text{vertex $\epsilon$ of the cube }\{i,i'\}\times\{j,j'\}\times\{k,k'\}),
\]
where the vertex $0$ is $(i,j,k)$ and the six indices are uniformly distributed subject to $i\ne i'$, $j\ne j'$, $k\ne k'$. For fixed $i',j',k'$, seven of the eight terms depend on at most two of the variables $i,j,k$. So $\sum_{i,j,k}\abs D\ge\norm\lambda_*$. The terms with $i=i'$, $j=j'$ or $k=k'$ vanish, so
$\E\abs D\ge\norm\lambda_*/(n-1)^3$. By \eqref{eq:gain}
\[
\max_\obj\lambda-\lambda(u)\ge\frac q2\cdot\frac{\norm\lambda_*}{(n-1)^3}=\frac{n^2}{8(n-1)^3}\norm\lambda_*\ge\frac1{8n}\norm\lambda_* ,
\]
and Lemma~\ref{lem:dual} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ball}\textup{(b)}]
Here $E=E(K_N)\times\col$, $G$ is the product of the symmetric groups of the vertices and of the colours, and $u=\frac1{N-1}$. Functions of the form $(ab,\gamma)\mapsto\phi(a,\gamma)+\phi(b,\gamma)+\psi(ab)$ belong to
$Z^\perp$. Take a one-factorization of $K_{N/2}$ and replace each vertex by two twins. An edge $ab$ of colour $\gamma$ becomes a $4$-cycle, which we cut into two matchings of colours $(\gamma,0)$ and $(\gamma,1)$; the pairs of twins form the last colour. This one-factorization of $K_N$ has
$q=\binom{N/2}2=\frac{N(N-2)}8$ edge-disjoint $4$-cycles coloured alternately with two colours, which can be exchanged independently.

After the renaming, such a cycle is $abxy$, with $ab,xy$ of colour $\gamma$ and $bx,ya$ of colour $\gamma'$, and $(a,b,x,y;\gamma,\gamma')$ is uniformly distributed subject to $a,b,x,y$ distinct and $\gamma\ne\gamma'$. The difference is, up to sign, $D=D_\gamma-D_{\gamma'}$ with
$D_\gamma=\lambda(ab,\gamma)+\lambda(xy,\gamma)-\lambda(bx,\gamma)-\lambda(ya,\gamma)$. Fix $a,b,\gamma$, and average over $x,y$. Put $S(v)=\sum_{f\ni v}\lambda(f,\gamma)$ and $S=\sum_f\lambda(f,\gamma)$. The average of $D_\gamma$ is
\[
h(ab,\gamma)=\lambda(ab,\gamma)+\frac{S-S(a)-S(b)+\lambda(ab,\gamma)}{\binom{N-2}2}-\frac{S(a)+S(b)-2\lambda(ab,\gamma)}{N-2} .
\]
The total coefficient of $\lambda(ab,\gamma)$ is $\frac{N-1}{N-3}$, and the rest belongs to $Z^\perp$. Averaging also over $\gamma'\ne\gamma$ we get $\E[D\mid ab,\gamma]=\frac{N-1}{N-2}h(ab,\gamma)-\psi(ab)$ for some function $\psi$. Sum the absolute values over the $\frac12N(N-1)^2$ pairs $(ab,\gamma)$ to obtain
\[
\tfrac12N(N-1)^2\,\E\abs D\ge\frac{(N-1)^2}{(N-2)(N-3)}\norm\lambda_* .
\]
By \eqref{eq:gain} the gain is at least $\frac q2\E\abs D\ge\frac1{8(N-3)}\norm\lambda_*\ge\frac1{8(N-1)}\norm\lambda_*$.
\end{proof}

The proofs give the slightly larger bounds
\begin{equation}\label{eq:radii}
\frac{n^2}{8(n-1)^3}\qquad\text{and}\qquad\frac1{8(N-3)}
\end{equation}
for the deviations.

\section{The lower bound on the entries, and two consequences}\label{sec:sharp}

\subsection{Counterexamples}
\begin{proof}[Proof of Theorem~\ref{thm:sharp}\textup{(a)}]
Let $N=2h$ with $h$ odd, and split the vertices into two sets $S,S'$ of size $h$. Fix a colour $\gamma_*$, and put $\delta'=\delta\frac{h-1}h$. For the colour $\gamma_*$ let $(N-1)w$ be equal to $1+\delta$ on the edges inside $S$ or $S'$ and to $1-\delta'$ on the edges between $S$ and $S'$. For each of the $N-2$ other colours let these values be $1-\frac\delta{N-2}$ and $1+\frac{\delta'}{N-2}$. The sum over the colours is $1$ for each edge. A vertex has $h-1$ neighbours on its side and $h$ on the other side, and $(h-1)\delta=h\delta'$, so the sum over the edges at a vertex is $1$ for each colour. Moreover $\abs{w-\frac1{N-1}}\le\frac\delta{N-1}$.

Since $h$ is odd, every perfect matching has an edge between $S$ and $S'$. If $w$ were given by a random one-factorization, the expected number of such edges in $F_{\gamma_*}$ would be at least $1$. So $1\le h^2\frac{1-\delta'}{N-1}=\frac{h(h-\delta(h-1))}{2h-1}$,
which is equivalent to $\delta\le\frac{h-1}h=1-\frac2N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}\textup{(b)}]
Let $y$ be the array \eqref{eq:vertex}. We first show that $y$ is the \emph{only} tristochastic array whose support is contained in that of $y$. Let $z$ be such an array and put $z_{111}=\xi$. In row $1$, the cell $(1,1)$ gives $z_{113}=1-\xi$ and the symbol $1$ gives $z_{131}=1-\xi$. In column $1$, the symbol $1$ gives $z_{311}=1-\xi$, so $z_{312}=\xi$, and the symbol $3$ gives $z_{213}=\xi$, so $z_{212}=1-\xi$. In row $2$, the symbol $2$ gives $z_{232}=\xi$, so $z_{231}=1-\xi$, and the symbol $1$ gives $z_{221}=\xi$.
In row $3$, the symbol $1$ gives $z_{321}=\xi$. Finally in column $2$ the symbol $1$ gives $z_{221}+z_{321}=1$, that is, $\xi=\frac12$, and the other entries are determined as well.

Let $s$ be odd. Divide the rows, the columns and the symbols of an array of order $3s$ into three classes of size $s$, and put $w_{ijk}=\frac1sy_{[i][j][k]}$, where $[i]$ is the class of $i$. This array is tristochastic, with entries at most $\frac1s$. If a Latin square is contained in its support, let $N_{abc}$ be the number of its cells in the rows of class $a$ and
the columns of class $b$ which contain a symbol of class $c$. Then $N_{abc}/s^2$ is a tristochastic array contained in the support of $y$. So it is equal to $y$, and $N_{111}=\frac{s^2}2$, which is impossible because $s$ is odd. For $n=3sm$, take a Latin square of order $m$ and replace each cell by an array of order $3s$ as above, on the corresponding rows, columns and symbols. A Latin square in the support of the resulting array $w$ would contain, in each of these blocks, a Latin square of order $3s$ in the support of the array above.

Finally put $w'=(1-\eta)w+\frac\eta n$ with $\eta=\frac1{10s^2}$. Its entries lie between $\frac1{10s^2n}$ and $\frac1s$. If $w'$ is given by a random Latin square, then one of the blocks above, which has $9s^2$ cells, always contains a cell whose symbol lies outside the support of $w$ in that cell. But the expected number of such cells is
at most $9s^2\eta<1$, a contradiction.
\end{proof}

Let $\kappa_0>0$. Taking $s\ge1/\kappa_0$ odd and $c=\frac1{10s^2}$ in part (b), we see that for infinitely many $n$ there are arrays with $\frac cn\le w\le\kappa_0$ which are not realizable. So in Theorem~\ref{thm:latin} the bound $\kappa/\log n$ cannot be replaced by a constant which does not depend on $c$. Similarly, taking $n=3sm$ with $s$ odd of order $n^\beta$, we see that the exponent $\kappa'$ in Theorem~\ref{thm:small} is at most $2\beta$.

\subsection{Two direct consequences}\label{sec:cons}
The following statements contain no new idea. For a single matrix the first one is the theorem of Birkhoff and von Neumann.

\begin{corollary}\label{cor:birkhoff}
Let $0<c<1$, and let $\kappa$ and $n_0$ be as in Theorem~\ref{thm:latin}. If $n$ is large, $1\le k\le(1-c)n$, and $W_1,\dots,W_k$ are doubly stochastic $n\times n$ matrices with entries in $[\frac cn,\frac\kappa{\log n}]$ and with $\sum_iW_i\le1-c$ entry by entry, then there are random permutations $\sigma_1,\dots,\sigma_k$ of $[n]$ with $\Prob(\sigma_i(x)=y)=W_i(x,y)$ for all $i,x,y$, such that always $\sigma_i(x)\ne\sigma_j(x)$ for all $x$ and all $i\ne j$.
\end{corollary}

\begin{proof}
For $k<i\le n$ let $W_i=\frac1{n-k}\bigl(1-\sum_{j\le k}W_j\bigr)$. This matrix is doubly stochastic, with entries between $\frac c{n-k}\ge\frac cn$ and $\frac1{n-k}\le\frac1{cn}$. Apply Theorem~\ref{thm:latin} to $w_{ixy}=W_i(x,y)$ and take the first $k$ rows of the Latin square.
\end{proof}

\begin{corollary}\label{cor:density}
Let $0<c\le C$, and let $W\colon[0,1]^3\to[c,C]$ be a measurable function whose integral is $1$ on almost every line parallel to a coordinate axis. For $n$ large there is a random Latin square $L_n$ of order $n$ with
\[
\Prob\bigl(L_n(i,j)=k\bigr)=n^2\int_{I_i\times I_j\times I_k}W\quad\text{for all }i,j,k,\qquad I_i=\bigl[\tfrac{i-1}n,\tfrac in\bigr],
\]
such that $\sup_R\bigl|\frac1{n^2}\#\{(i,j):(\frac in,\frac jn,\frac{L_n(i,j)}n)\in R\}-\int_RW\bigr|\to0$ in probability, where $R$ runs over the boxes contained in $[0,1]^3$.
\end{corollary}

\begin{proof}
The right side is a tristochastic array with entries between $\frac cn$ and $\frac Cn$. Apply Theorem~\ref{thm:entropy} with $\eta$ tending slowly to $0$; a box differs from a union of cells $I_i\times I_j\times I_k$ by $O(\frac1n)$, both for the count and for the integral.
\end{proof}

The hypothesis $W\ge c>0$ cannot be dropped: for the density $3y_{abc}$ on the boxes of side $\frac13$, where $y$ is the array \eqref{eq:vertex}, and $n=3s$ with $s$ odd, there is no such $L_n$, by the proof of Theorem~\ref{thm:sharp}(b).

\section{One-factorizations of complete graphs}\label{sec:fact}

\emph{Sections~\ref{sec:fact} and~\ref{sec:ham} form the second part of the paper. They use published theorems which we quote without proof. The statement of Theorem~\ref{thm:onefact} has been verified in Lean, but by a different proof (Section~\ref{sec:formal}); nothing else in these two sections has been verified formally.}

We prove Theorem~\ref{thm:onefact}. The construction is that of Section~\ref{sec:latin}: the colours are treated one after the other, in a random order, and each receives a random perfect matching with exactly prescribed conditional probabilities. Two theorems replace that of Birkhoff: a theorem of Edmonds for the drawing of the matchings, and a theorem of K\"uhn and Osthus for the last colours.

\begin{theorem}[Edmonds~\cite{Edm65}]\label{thm:edmonds}
Let $N$ be even and let $X\colon E(K_N)\to[0,\infty)$ satisfy $\sum_{e\ni v}X(e)=1$ for every vertex $v$, and $\sum_{e\in\partial W}X(e)\ge1$ for every set $W$ of vertices of odd size, where $\partial W$ is the set of the edges with exactly one end in $W$. Then there is a random perfect matching which contains each edge $e$ with probability $X(e)$.
\end{theorem}

For $0<\nu\le\chi<1$, a graph $G$ on $N$ vertices is a \emph{robust $(\nu,\chi)$-expander} if for every set $S$ of vertices with $\chi N\le\abs S\le(1-\chi)N$, at least $\abs S+\nu N$ vertices of $G$ have at least $\nu N$ neighbours in $S$.

\begin{theorem}[K\"uhn and Osthus {\cite[Theorem~1.2]{KO14}}]\label{thm:ko}
For every $\alpha'>0$ there exists $\chi>0$ such that for every $\nu>0$ there exists $N_1=N_1(\alpha',\nu,\chi)$ for which the following holds. Suppose that $G$ is an $r$-regular graph on $N\ge N_1$ vertices, where $r\ge\alpha'N$ is even, and that $G$ is a robust $(\nu,\chi)$-expander. Then $G$ has a Hamilton
decomposition, that is, a partition of its edges into Hamilton cycles.
\end{theorem}

We have used version~2 of arXiv:1203.0659. No value is given for $N_1$. We may always suppose that $\chi\le\frac12$, since a robust $(\nu,\chi)$-expander is also a robust $(\nu,\chi')$-expander for $\chi'\ge\chi$.

\begin{lemma}\label{lem:robust}
Let $0<\chi\le\frac12$, $0<\alpha\le1$ and $\nu=\frac{\chi\alpha}7$. A regular graph $G$ on $N$ vertices in which any two distinct vertices have at least $\alpha N$ common neighbours is a robust $(\nu,\chi)$-expander.
\end{lemma}

\begin{proof}
Let $r$ be the degree, let $\chi N\le\abs S\le(1-\chi)N$, let $S^c$ be the complement of $S$, and let $R$ be the set of the vertices with at least $\nu N$ neighbours in $S$. Suppose that $\abs R<\abs S+\nu N$. Write $d_S(z)$ for the number of neighbours of $z$ in $S$. Counting the triples $(x,y,z)$ with $x\in S$, $y\in S^c$ and $z$ adjacent to both, we get
\[
\tfrac12\chi\alpha N^3\le\alpha N\abs S\abs{S^c}\le\sum_zd_S(z)\,d_{S^c}(z)\le\nu N^3+N\sum_{z\in R}d_{S^c}(z).
\]
As $\sum_{z\in R}d_S(z)\ge r\abs S-\nu N^2$, the last sum is at most $r\abs R-r\abs S+\nu N^2\le2\nu N^2$. So $\frac12\chi\alpha\le3\nu$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:onefact}]
We describe the changes with respect to Section~\ref{sec:latin}. By Lemma~\ref{lem:approx} it is enough to prove the analogue of Proposition~\ref{prop:latin}: if $\frac aN\le Y\le\frac\kappa{\log N}$ and $Y$ satisfies \eqref{eq:factsums}, there is a random one-factorization with marginals $p$ such that $\abs{p-Y}\le\frac{2\eps}aY$, where $\eps=\frac a{100}$. The constants are those of \S\ref{ss:const} with $N$ in place of $n$, except that $q$ is the smallest even integer $\ge\eps N$, and $m=N-1-q$.

\emph{Notation.} The colours are ranked, $Y(uv,k)$ is the weight of the edge $uv$ for the colour of rank $k$, $A_k(uv)=\sum_{j\ge k}Y(uv,j)$, and an edge is free at time $k$ if it belongs to none of the matchings $M_0,\dots,M_{k-1}$. We define $h_k(uv)$ as before, and
\[
S_k(v,c)=\sum_{u\ne v}Y(uv,c)\,h_k(uv),\qquad T_k(v,v')=\sum_{u\ne v,v'}h_k(uv)\,h_k(uv').
\]
At time $0$ these are $1$ and $N-2$. The state is good if $\abs{S_k-1}\le E_k$ and $T_k(v,v')\ge\frac N2$ for all $v\ne v'$ and $c$.

\emph{Correction.} Let $D$ be a graph on the $N$ vertices in which any two vertices have at least $\alpha N$ common neighbours and all degrees are at least $\delta N$, and let $\abs{b_v}\le t$. Then there is a function $f$ on $E(D)$ with $\sum_{e\ni v}f(e)=b_v$ for all $v$ and $\abs f\le\frac{3t}{\delta\alpha N}$. Indeed, for a vertex $v$ let $\mathcal P_v$ be the set of the ordered pairs $(u,u')$ such that $vuu'$ is a triangle of $D$; it has at least $\delta\alpha N^2$ elements. On each such triangle the function equal to
$\frac12$ on $vu$ and $vu'$ and to $-\frac12$ on $uu'$ has sum $1$ at $v$ and $0$ at $u$ and $u'$. Let $f$ be the sum over $v$ and $(u,u')\in\mathcal P_v$ of these functions, multiplied by $b_v/\abs{\mathcal P_v}$. For an edge $xy$, the terms with $v=x$, those with $v=y$ and those with $v\notin\{x,y\}$ contribute at most $\frac{Nt}{\delta\alpha N^2}$ each.

\emph{One step.} As in \S\ref{ss:draw}, in a good state at time $k<m$ two vertices have at least $\frac{s^2}2N$ common neighbours in the graph of free edges, and $\zeta(uv)=Y(uv,k)h_k(uv)$ can be corrected to $X=\zeta+f$, with $\abs f\le\frac{\varphi_k}N$, zero outside the free edges, such that all the sums of $X$ at the vertices are $1$. On free edges $X\ge\frac{a-\varphi}N\ge\frac a{2N}$, and everywhere $X\le\frac{2\omega}s$ for $N$ large.

We check the second condition of Theorem~\ref{thm:edmonds}. Let $W$ have odd size. Since $N$ is even we may suppose $\abs W\le\frac N2$, and also $\abs W\ge3$. If $\abs W\le\frac s{4\omega}$, then $X(\partial W)\ge\abs W-\abs W^2\frac{2\omega}s\ge\frac{\abs W}2>1$. Suppose that $\abs W>\frac s{4\omega}$. For $x\in W$, $y\notin W$ and each common free neighbour $z$ of $x$ and $y$, one of the edges $xz$, $yz$ is in $\partial W$. A given free edge of $\partial W$ is obtained at most $N$ times in this way. So $\partial W$ contains at least
$\frac1N\abs W\cdot\frac N2\cdot\frac{s^2}2N=\frac{s^2}4\abs WN$ free edges, and
\[
X(\partial W)\ge\frac a{2N}\cdot\frac{s^2}4\abs WN\ge\frac{as^3}{32\omega}\ge1
\]
for $N$ large, since $\omega\to0$. So there is a random perfect matching $M_k$ with $\Prob_k(e\in M_k)=X(e)$ for every edge $e$.

\emph{Statistics.} For a vertex $v$ let $M_k(v)$ be its partner in $M_k$; so $\Prob_k(M_k(v)=u)=X(uv)$. With $M_k(v)$ in place of $\tau(x)$, \eqref{eq:update} and the proof of Lemma~\ref{lem:rows} hold without change. In Lemma~\ref{lem:codeg}, the vertices $M_k(v)$ and $M_k(v')$ are different, and we put $G(v)=G(v')=0$, which takes care of the case $vv'\in M_k$. At time $0$ we have $T_0=N-2$ instead of $N$, which adds only $\frac{2\Lambda}N$ to the exponent. The potential has at most $3N^2$ terms, and a bad state occurs with probability at most $5N^{-2}$, as in \eqref{eq:bad}.

\emph{The last colours.} Suppose that no bad state has occurred up to time $m$. The graph $D_m$ of free edges is $q$-regular, $q\ge\eps N$ is even, and any two vertices have at least $\frac{s^2}2N$ common neighbours in it. Let $\chi$ be given by Theorem~\ref{thm:ko} for $\alpha'=\eps$. By Lemma~\ref{lem:robust}, $D_m$ is a robust $(\nu,\chi)$-expander with $\nu=\frac{\chi s^2}{14}$, which depends only on $a$. So for $N$ large $D_m$ has a Hamilton decomposition. As $N$ is even, each Hamilton cycle is a union of two perfect matchings. We assign the resulting $q$ perfect matchings of $D_m$ to the last $q$ colours
by a uniformly random bijection. If a bad state occurs, we discard everything and take a fixed one-factorization of $K_N$.

\emph{Marginals.} Given $D_m$, without a bad state, every edge of $D_m$ receives each of the last colours with probability $\frac1q$. So Lemma~\ref{lem:early} holds, up to an additional error of at most $5N^{-2}$, and the end of the proof is the same, with $N-1$ colours instead of $n$ symbols.
\end{proof}

\section{Hamilton decompositions, and smaller entries}\label{sec:ham}

We do not know how to draw a random Hamilton cycle with exactly prescribed conditional probabilities. For Theorem~\ref{thm:hamilton} we therefore proceed differently: all the early colours are treated at the same time, first approximately, by a theorem on hypergraph matchings, and then completed with a small \emph{reserve} of edges. The last colours are treated as before.

\subsection{The theorem of Ehard, Glock and Joos}
The \emph{codegree} of two distinct vertices of a hypergraph is the number of edges that contain both. For a set $M$ of edges and a function $\omega$ on the edges, $\omega(M)=\sum_{e\in M}\omega(e)$.

\begin{theorem}[Ehard, Glock and Joos {\cite[Theorem~1.2]{EGJ20}}]\label{thm:egj}
Suppose $\delta\in(0,1)$ and $R\in\mathbb N$ with $R\ge2$, and let $\eps:=\delta/50R^2$. Then there exists $\Delta_0$ such that for all $\Delta\ge\Delta_0$ the following holds. Let $\Hyp$ be an $R$-uniform hypergraph with maximum degree at most $\Delta$ and maximum codegree at most $\Delta^{1-\delta}$, and with $e(\Hyp)\le\exp(\Delta^{\eps^2})$. Suppose
that $\mathcal W$ is a set of at most $\exp(\Delta^{\eps^2})$ functions $E(\Hyp)\to[0,\infty)$. Then there exists a matching $\Mat$ in $\Hyp$ such that
$\omega(\Mat)=(1\pm\Delta^{-\eps})\,\omega(E(\Hyp))/\Delta$ for all $\omega\in\mathcal W$ with $\omega(E(\Hyp))\ge\Delta^{1+\delta}\max_{e\in E(\Hyp)}\omega(e)$.
\end{theorem}

We have used version~1 of arXiv:1907.09946. We also use McDiarmid's inequality~\cite{McD89}: if $X$ is a function of independent variables and changing the $i$th variable changes $X$ by at most $c_i$, then $\Prob(X\le\E X-t)\le\exp(-2t^2/\sum c_i^2)$. Sums over a random subset of given size satisfy the usual exponential inequalities, by a theorem of Hoeffding~\cite[Theorem~4]{Hoe63}.

\subsection{Parameters and random choices}\label{ss:hparam}
Let $N$ be odd, and let $\col$ be a set of $r=\frac{N-1}2$ colours. By Lemma~\ref{lem:approx} with $\delta=\frac12$ it is enough to prove the following. Let $a=\frac c2$, let $Y$ satisfy the equations of Theorem~\ref{thm:hamilton}, and let $\frac aN\le Y\le2N^{-\beta}$. If $N$ is large, there is a random Hamilton decomposition
$(H_\gamma)$ with $\abs{p-Y}\le\frac14Y$, where $p(e,\gamma)=\Prob(e\in H_\gamma)$. Note that $a\le3$, because the sum of $Y(e,\gamma)$ over the $N-1$ edges $e$ at a vertex is $2$; so $\eps<\frac1{200}$ below.

The constants are chosen in the following order: $\eps_-=\frac a{1600}$ and $\rho_-=\frac{\eps_-}3$; then $\chi\le\frac12$ given by Theorem~\ref{thm:ko} for $\alpha'=\frac{\eps_-}2$, and $\nu=\frac{\chi\rho_-^2}{28}$, given by Lemma~\ref{lem:robust} for $\alpha=\frac{\rho_-^2}4$; then an integer $k\ge4$, large enough depending on $a$; finally
$N$ is large. Let $q$ be an integer with $\eps:=\frac qr\in[\eps_-,2\eps_-]$, let $\rho:=\frac\eps3\ge\rho_-$, and
\begin{gather*}
\theta:=N^{-\beta/4},\qquad\Delta:=N^3,\qquad\theta_1:=N^{-3\beta/3200},\qquad\eps_0:=N^{-\beta/2000},\\
B:=\frac N{\sqrt k},\qquad K:=\frac{\rho^4aN}{10},\qquad\zeta:=\frac{8N}{kK}=\frac{80}{k\rho^4a} .
\end{gather*}
So $2\theta_1+20\theta\le\eps_0$ for $N$ large, and $\zeta$ is as small as we like by the choice of $k$.

The random choices are independent of each other. The \emph{reserve} $\Gamma\subset E(K_N)$ contains each edge with probability $\rho$. The set $\final\subset\col$ of the \emph{final colours} is uniformly random of size $q$; the colours of $\early=\col\setminus\final$ are \emph{early}. For each $\gamma\in\col$ and each vertex $v$ a \emph{level} $\pi_\gamma(v)$ is uniform in $[k]$. An edge $uv$ is
\emph{allowed} for $\gamma$ if $\abs{\pi_\gamma(u)-\pi_\gamma(v)}=1$, which has probability $\frac{2(k-1)}{k^2}$. The pair $(v,\gamma)$ has an \emph{upper slot} if $\pi_\gamma(v)<k$ and a \emph{lower slot} if $\pi_\gamma(v)>1$; they will receive the edge of colour $\gamma$ from $v$ to the next level and to the previous one. Let $\Good$ be the event that the following
hold.
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item\label{H1} For every slot of a pair $(v,\gamma)$, the sum of $\frac k2Y(uv,\gamma)$ over the vertices $u$ of the corresponding level with $uv\notin\Gamma$ is $1-\rho\pm\theta$.
\item\label{H2} For every edge $e$, the sum of $\frac k2Y(e,\gamma)$ over the colours $\gamma\in\early$ for which $e$ is allowed is $(1-\frac1k)(1-\eps)\pm2\theta$.
\item\label{H3} For all $x\ne y$ and all $\gamma$ there are at least $\frac{\rho^4N^2}{4k}$ edges $uv\notin\Gamma$ allowed for $\gamma$, with $u,v\notin\{x,y\}$, such that $xu,xv,yu,yv\in\Gamma$. We call them the \emph{$\gamma$-switches} of $x,y$.
\item\label{H4} For every $\gamma$, at most $\frac{3N}k$ vertices $v$ have $\pi_\gamma(v)\in\{1,k\}$; for every $v$, at most $\frac{3N}k$ colours $\gamma$ have $\pi_\gamma(v)\in\{1,k\}$. Any two vertices have at least $\frac{\rho^2}2N$ common neighbours in $\Gamma$.
\end{enumerate}

We have $\Prob(\Good)\ge1-\eta_0$ with $\eta_0\le\exp(-N^{\beta/3})$. For \ref{H1}, condition on $\pi_\gamma(v)$: the terms are independent, in $[0,kN^{-\beta}]$, and the mean is $\frac k2\cdot\frac1k(1-\rho)\cdot2=1-\rho$; by Bernstein's inequality the sum deviates by more than $\theta$ with probability at most $2\exp(-N^{\beta/2}/C_k)$. For \ref{H2}, in the same way, $\sum_{\gamma\in\final}Y(e,\gamma)=\eps\pm\theta$, and then, given $\final$, the mean is
$\frac k2\cdot\frac{2(k-1)}{k^2}(1-\eps\pm\theta)$. For \ref{H3} the mean is $\binom{N-2}2\rho^4(1-\rho)\frac{2(k-1)}{k^2}\ge\frac{\rho^4N^2}{2k}$. The number of $\gamma$-switches is changed by at most $N$ by each of the $3N$ variables
$\1[xz\in\Gamma]$, $\1[yz\in\Gamma]$, $\pi_\gamma(z)$, and by at most $1$ by the variables $\1[uv\in\Gamma]$, so McDiarmid's inequality applies. \ref{H4} follows from Chernoff's inequality.

\subsection{Long paths}
Fix a value of $(\Gamma,\final,\pi)$ for which $\Good$ holds. For $\gamma\in\early$ and $e\notin\Gamma$ allowed for $\gamma$ put
\[
Y'(e,\gamma)=\frac{1-4\theta}{1-\rho}\cdot\frac k2\,Y(e,\gamma),\qquad\mu(e,\gamma)=\lfloor\Delta Y'(e,\gamma)\rfloor,
\]
and $Y'=\mu=0$ for the other pairs. We want a random family of path systems. Theorem~\ref{thm:egj} gives only one matching, so we introduce a \emph{time} $t\in[\Delta]$ and ask for one family at each time. Let $\Hyp$ be the hypergraph whose vertices are the \emph{copies} $(e,\gamma,j)$ with $1\le j\le\mu(e,\gamma)$, the pairs $(e,t)$, and the pairs (slot of $(v,\gamma)$, $t$), for $\gamma\in\early$ and $t\in[\Delta]$. For every copy $(uv,\gamma,j)$, with $\pi_\gamma(v)=\pi_\gamma(u)+1$, and every $t$, it has the edge of
\emph{type} $(uv,\gamma)$ and time $t$ which consists of
\[
(uv,\gamma,j),\quad(uv,t),\quad(\text{upper slot of }(u,\gamma),t),\quad(\text{lower slot of }(v,\gamma),t).
\]
We apply Theorem~\ref{thm:egj} with $R=4$ and $\delta=\frac\beta4$, so that $\Delta^\delta=N^{3\beta/4}$ and the error is $\Delta^{-\beta/3200}=\theta_1$. The degree of a copy is $\Delta$. By \ref{H1} the degree of a slot is at most $\Delta\frac{(1-4\theta)(1-\rho+\theta)}{1-\rho}\le\Delta$, and at least $(1-8\theta)\Delta$. By \ref{H2} the degree of $(e,t)$ is at most $\Delta\frac{(1-\frac1k)(1-\eps)+2\theta}{1-\rho}\le\Delta$. A copy and another vertex determine $t$, and two vertices of
the other kinds determine the type and $t$; so the codegrees are at most $\max(1,\max\mu)\le4k\Delta N^{-\beta}\le\Delta^{1-\delta}$. Moreover $e(\Hyp)\le N^3\Delta^2$, a power of $N$. We use the indicators $\omega$ of the following sets of edges; there are polynomially many, and each must have at least $\Delta N^{3\beta/4}$ elements.
\begin{itemize}
\item The edges of type $(e,\gamma)$: there are $\Delta\mu(e,\gamma)\ge\Delta N^{3/2}$ of them.
\item The edges of time $t$ and colour $\gamma$: at least $(N-\frac{3N}k)(1-8\theta)\Delta$, by \ref{H4}.
\item The edges of time $t$ which contain a slot of $v$, for some colour: at least $(2\abs\early-\frac{3N}k)(1-8\theta)\Delta$.
\item For $x\ne y$, the edges of time $t$ and type $(uv,\gamma)$ with $uv$ a $\gamma$-switch of $x,y$: by \ref{H3}, at least $\frac{\rho^4N^2}{4k}\bigl((1-4\theta)\frac k2\cdot\frac{a\Delta}N-1\bigr)\ge\frac19\rho^4aN\Delta$.
\end{itemize}
Let $\Mat$ be the resulting matching, and let $M_t^\gamma$ be the set of edges $e$ such that $\Mat$ contains an edge of type $(e,\gamma)$ and time $t$. For given $t$ the sets $M_t^\gamma\subset E(K_N)\setminus\Gamma$, $\gamma\in\early$, are disjoint. In $M_t^\gamma$ every vertex has at most one
edge to the next level and at most one to the previous level. So $M_t^\gamma$ is a union of vertex-disjoint paths along which the level increases; vertices without edges are regarded as paths with one vertex. Let $d_t^\gamma(v)=2-\deg_{M_t^\gamma}(v)$ be the \emph{deficit} of $v$, and let $\tm$ be uniform in $[\Delta]$. For $\gamma\in\early$ we obtain:
\begin{enumerate}[label=\textup{(N\arabic*)}]
\item\label{N1} $\Prob(e\in M_\tm^\gamma)=(1\pm\eps_0)\frac k{2(1-\rho)}Y(e,\gamma)$ if $e\notin\Gamma$ is allowed for $\gamma$, since each copy of $(e,\gamma)$ is used at most once, and at most one copy at each time.
\item\label{N2} $\abs{M_t^\gamma}\ge N-\frac{3N}k-\eps_0N$, so that $M_t^\gamma$ has at most $\frac{4N}k$ paths. For every $v$, $\sum_{\gamma'\in\early}d_t^{\gamma'}(v)\le\frac{4N}k$. Moreover $\E d_\tm^\gamma(v)\le\1[\pi_\gamma(v)\in\{1,k\}]+\eps_0$, since each slot is used at time $\tm$ with probability at least $(1-\theta_1)(1-8\theta)$.
\item\label{N3} For all $x\ne y$, at least $K$ of the $\gamma$-switches of $x,y$ belong to $M_t^\gamma$.
\end{enumerate}

\subsection{Joining the paths}
Fix also $t$. We treat the colours $\gamma\in\early$ one after the other. The current edges of colour $\gamma$ always form a union of vertex-disjoint paths covering all vertices; at the beginning this is $M_t^\gamma$. As long as there are at least two paths, take two of them, $P$ and $Q$, by some fixed rule, an end $x$ of $P$ and an end $y$ of $Q$; the end of a path with one vertex is this vertex.
When only one path remains, it is a Hamilton path, and $x\ne y$ are its two ends. Let $U\subset\Gamma$ be the set of the reserve edges used so far, and let the \emph{load} $\ell(v)$ be the number of edges of $U$ at $v$. The \emph{candidates} are the $\gamma$-switches $uv\in M_t^\gamma$ of $x,y$ which have not been removed before and which satisfy $xu,xv,yu,yv\notin U$ and $\ell(u),\ell(v)\le B$. We choose a candidate uniformly at random and remove it. Then we name its ends
$u$ and $v$ in the order given below, and add the edges $xu$ and $yv$ to the colour $\gamma$ and to $U$ (Figure~\ref{fig:switch}).
\begin{itemize}
\item If $uv$ lies in a third path, the order is arbitrary. The two parts of this path are joined to $P$ and to $Q$. Three paths have become two.
\item If $uv$ lies in $P$, let $u$ be the end of $uv$ which is closer, on $P$, to the end of $P$ other than $x$. After removing $uv$ and adding $xu$, the vertices of $P$ form a path that ends at $v$, and the edge $yv$ joins it to $Q$. Two paths have become one. If $uv$ lies in $Q$, exchange the roles of $(P,x,u)$ and $(Q,y,v)$.
\item If there is only one path, let $u$ be the end of $uv$ closer to $y$. After removing $uv$ and adding $xu$ we have a Hamilton path from $y$ to $v$, and $yv$ closes it to a Hamilton cycle.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=0.85cm]
\node[pt] (p0) at (0,1.6) {}; \node[pt,label=above:$u$] (u) at (2,1.6) {}; \node[pt,label=above:$v$] (v) at (2.9,1.6) {}; \node[pt,label=above:$x$] (x) at (5,1.6) {};
\node[pt,label=below:$y$] (y) at (2.9,0.3) {}; \node[pt] (q0) at (5,0.3) {};
\draw[old] (p0)--(u); \draw[old] (v)--(x); \draw[old] (y)--(q0); \draw[gone] (u)--(v);
\draw[new] (u) to[out=40,in=140] (x); \draw[new] (v)--(y);
\node[left] at (p0) {$P$}; \node[right] at (q0) {$Q$};
\end{tikzpicture}
\caption{Two paths become one. The dashed edge is removed; the two blue edges, taken from the reserve, are added.}\label{fig:switch}
\end{figure}

The number of paths decreases by one at each step, and the last step gives a Hamilton cycle $H_\gamma$. So there are at most $\frac{4N}k$ steps in each colour, and at most $\frac{2N^2}k$ in total. The cycles $H_\gamma$, $\gamma\in\early$, are disjoint, because each edge of $\Gamma$ is used at most once.

\begin{lemma}\label{lem:choices}
If $k$ is large enough, there are always at least $K/2$ candidates, and $\ell(z)\le\frac{4N}k+B+1$ for every $z$ at every moment.
\end{lemma}

\begin{proof}
A step in which $z$ is one of the two ends $x,y$ increases by one the degree of $z$ in the colour $\gamma$; a step in which $z$ is one of $u,v$ does not change it. At the end this degree is $2$. So $z$ is one of the ends in at most $d_t^\gamma(z)$ steps of the colour $\gamma$, hence in at most $\frac{4N}k$ steps in total, by \ref{N2}. As $u$ or $v$ it is used only while its load is at most $B$. This gives the bound on $\ell(z)$.

By \ref{N3} at least $K$ $\gamma$-switches of $x,y$ belong to $M_t^\gamma$. At most $\frac{4N}k$ of them have been removed. The sum of the loads is at most $\frac{8N^2}k$, so at most $\frac{8N}{\sqrt k}$ vertices have load greater than $B$; each lies in at most two edges of $M_t^\gamma$. Each edge of $U$ at $x$ or $y$ excludes at most two edges of $M_t^\gamma$. So at most
\[
\frac{4N}k+\frac{16N}{\sqrt k}+4\Bigl(\frac{4N}k+\frac N{\sqrt k}+1\Bigr)\le\frac{50N}{\sqrt k}\le\frac K2
\]
edges are excluded, if $\sqrt k\ge1000/(\rho_-^4a)$ and $N$ is large.
\end{proof}

\subsection{The final colours and the marginals}
The graph $D'=K_N\setminus\bigcup_{\gamma\in\early}H_\gamma$ is regular of degree $N-1-2(r-q)=2q$, which is even and at least $\frac{\eps_-}2N$. It contains $\Gamma\setminus U$, and by Lemma~\ref{lem:choices} the maximum degree of $U$ is at most $\frac{2N}{\sqrt k}\le\frac{\rho_-^2}8N$ if $k$ is large. By \ref{H4} any two vertices have at least $\frac{\rho_-^2}4N$ common neighbours in $D'$. By Lemma~\ref{lem:robust} and Theorem~\ref{thm:ko}, $D'$ has a partition into $q$ Hamilton cycles. We assign them to the colours of
$\final$ by a uniformly random bijection. If $\Good$ fails, we use a fixed Hamilton decomposition obtained for a good value of $(\Gamma,\final,\pi)$. It remains to estimate $p(e,\gamma)$.

\emph{Early colours, edges outside the reserve.} When $\Good$ holds, $\gamma\in\early$ and $e\in M_\tm^\gamma$, the edge $e$ is removed with probability at most $\frac{4N}k\cdot\frac2K=\zeta$. The edges $e\notin\Gamma$ which are not allowed for $\gamma$ are not in $H_\gamma$. The probability that $\gamma\in\early$, $e\notin\Gamma$ and $e$ is allowed for $\gamma$
is $(1-\eps)(1-\rho)\frac{2(k-1)}{k^2}$. With \ref{N1}, this case contributes $(1-\eps)(1-\frac1k)Y(e,\gamma)$ to $p(e,\gamma)$,
up to a factor between $(1-\zeta)(1-\eps_0)$ and $1+\eps_0$, and up to an error $O_k(\eta_0)$, which is much smaller than $\frac1N$.

\emph{Early colours, edges of the reserve.} Let $e=zz'\in\Gamma$. In each step in which $z$ is one of the two ends, the chosen edge contains $z'$ with probability at most $2\cdot\frac2K$, given the past. There are at most $d_\tm^\gamma(z)$ such steps, so when $\Good$ holds, $e\in H_\gamma$ has conditional probability at most $\frac4K\E[d_\tm^\gamma(z)+d_\tm^\gamma(z')\mid\Gamma,\final,\pi]$. By
\ref{N2}, and since the levels are independent of $(\Gamma,\final)$, the contribution of this case is at most
\[
\frac4K\cdot2\Bigl(\frac2k+\eps_0\Bigr)\le\frac{24}{kK}=\frac{240}{k\rho^4aN}\le\frac a{100N}\le\frac{Y(e,\gamma)}{100},
\]
if $k$ is large and then $N$ is large.

\emph{Final colours.} Let $e\notin\Gamma$. When $\Good$ holds, \ref{H2}, \ref{N1} and the bound on the removals give
\[
\Prob(e\in D'\mid\Gamma,\final,\pi)\le1-(1-\zeta)(1-\eps_0)\frac{(1-\frac1k)(1-\eps)-2\theta}{1-\rho}\le\eps+\frac1k+\zeta+\eps_0+2\theta\le2\eps .
\]
For $e\in\Gamma$ we bound this probability by $1$. Given $D'$, an edge of $D'$ receives each final colour with probability $\frac1q$. Since $\Gamma$ and $\final$ are independent, the contribution of the final colours is at most $\frac1q\cdot\eps(2\eps+\rho)\le\frac{3\eps^2}q=\frac{3\eps}r\le\frac{7\eps}N\le\frac{7a}{800N}\le\frac{Y(e,\gamma)}{100}$.

Adding the three contributions, and $\eta_0$ for the case where $\Good$ fails, we obtain $\abs{p-Y}\le\bigl(\eps+\frac1k+\zeta+2\eps_0+\frac2{100}\bigr)Y+\frac{o(1)}N\le\frac14Y$
for $k$ and then $N$ large. This proves Theorem~\ref{thm:hamilton}. \qed

\subsection{Latin squares with smaller entries}\label{ss:small}
We prove Theorem~\ref{thm:small} by the same method. Now the rows of the Latin square are the colours. A \emph{pair} is a pair (column, symbol), that is, an edge of $K_{n,n}$, and a \emph{vertex} is a column or a symbol. Each row must receive a perfect matching between columns and symbols, so levels are not needed. K\"onig's theorem, that a regular bipartite graph is a union of disjoint perfect matchings, replaces Theorem~\ref{thm:ko}; this is why the parameters may tend to $0$.

\emph{Parameters.} Let $\kappa'=\frac\beta{20000}$ and $a=\frac12n^{-\kappa'}$. By Lemma~\ref{lem:approx} with $\delta=\frac12$ it is enough to find, for every tristochastic $Y$ with $\frac an\le Y\le2n^{-\beta}$, a random Latin square with $\abs{p-Y}\le\frac14Y$. Let $q$ be an integer with $\eps:=\frac qn\in[\frac a{1200},\frac a{600}]$, let
\[
\rho:=\frac\eps3,\qquad B:=\sqrt{\eps_0}\,n,\qquad K:=\frac{\rho^2an}{10},
\]
and define $\theta,\Delta,\theta_1,\eps_0$ as in \S\ref{ss:hparam}, with $n$ in place of $N$. We write $C$ for constants, which may change from line to line. Since $a,\eps,\rho\ge n^{-\kappa'}/C$ and $K\ge n^{1-3\kappa'}/C$, we have for $n$ large
\begin{equation}\label{eq:smallpar}
\theta\le\rho,\qquad\theta+\eps_0+\frac{\eps_0n}K=o(\eps),\qquad\frac{\eps_0n}{aK}=o(1),\qquad10\sqrt{\eps_0}\,n\le\frac K2 .
\end{equation}
Indeed $\frac{\eps_0n}K\le Cn^{3\kappa'-\beta/2000}$, where $4\kappa'=\frac\beta{5000}<\frac\beta{2000}$, and $3\kappa'<\frac\beta{4000}$ gives the last inequality.

\emph{Random choices.} The reserve $\Gamma$ contains each pair with probability $\rho$, independently, and the set $\final$ of the $q$ final rows is uniformly random. A \emph{switch} of a column $x$ and a symbol $y$ is a pair $uv$ (symbol $u\ne y$, column $v\ne x$) with $xu,yv\in\Gamma$ and $uv\notin\Gamma$. Let $\Good$ be the event that
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item\label{S1} $\sum_{e\ni z,\,e\notin\Gamma}Y(e,\gamma)=1-\rho\pm\theta$ for every vertex $z$ and every row $\gamma$;
\item\label{S2} $\sum_{\gamma\in\early}Y(e,\gamma)=1-\eps\pm\theta$ for every pair $e$;
\item\label{S3} every column $x$ and symbol $y$ have at least $\frac14\rho^2n^2$ switches.
\end{enumerate}
The terms of the sums in \ref{S1} and \ref{S2} are at most $2n^{-\beta}$, so by Bernstein's inequality each condition fails with probability at most $2\exp(-\frac18n^{\beta/2})$. The mean number of switches is $(n-1)^2\rho^2(1-\rho)\ge\frac12\rho^2n^2$. It is changed by at most $n$ by each of the $2n$ variables $\1[xu\in\Gamma]$, $\1[yv\in\Gamma]$, and by at most $1$ by the others. By McDiarmid's inequality \ref{S3} fails for given $x,y$ with probability at most $\exp(-\frac1{24}\rho^4n)$, and
$\rho^4n\ge n^{1-4\kappa'}/C$. So $\Good$ fails with probability at most $\exp(-n^{\beta/3})$. In that case we take a fixed Latin square; this changes each probability by at most $\exp(-n^{\beta/3})=o(\frac an)$. From now on we fix $(\Gamma,\final)$ for which $\Good$ holds.

\emph{Almost all of the early rows.} For $\gamma\in\early$ and $e\notin\Gamma$ let $Y'(e,\gamma)=\frac{1-4\theta}{1-\rho}Y(e,\gamma)$ and $\mu(e,\gamma)=\lfloor\Delta Y'(e,\gamma)\rfloor$. The hypergraph has the vertices $(e,\gamma,j)$ with $1\le j\le\mu(e,\gamma)$, $(e,t)$ and $(z,\gamma,t)$, for vertices $z$ and times $t\in[\Delta]$, and its edges, of type $(xy,\gamma)$ and time $t$, are $\{(xy,\gamma,j),(xy,t),(x,\gamma,t),(y,\gamma,t)\}$. We apply Theorem~\ref{thm:egj} as before, with $R=4$ and $\delta=\frac\beta4$.
By \ref{S1} the degree of $(z,\gamma,t)$ is between $(1-8\theta)\Delta$ and $\Delta$. By \ref{S2} the degree of $(e,t)$ is at most $\Delta\frac{1-\eps+\theta}{1-\rho}\le\Delta$, since $\eps-\rho=2\rho\ge\theta$. The codegrees are at most $4\Delta n^{-\beta}\le\Delta n^{-3\beta/4}$. Moreover $e(\Hyp)\le n^2\Delta^2=n^8$, and there are polynomially many weights. The indicators of the following sets of edges are used as weights; each set must have at least $\Delta n^{3\beta/4}$ elements.
\begin{itemize}
\item The edges of type $(e,\gamma)$: there are $\Delta\mu(e,\gamma)$, and $\mu(e,\gamma)\ge\frac{a\Delta}{2n}\ge n^{2-\kappa'}/C$.
\item The edges of time $t$ and row $\gamma$, at least $n(1-8\theta)\Delta$, and the edges of time $t$ which contain a vertex $(z,\gamma,t)$ for a given $z$ and some $\gamma\in\early$, at least $(n-q)(1-8\theta)\Delta$.
\item The edges of time $t$ and type $(uv,\gamma)$ with $uv$ a switch of $x,y$. By \ref{S3} there are at least $\frac14\rho^2n^2\bigl((1-4\theta)\frac{a\Delta}n-1\bigr)\ge\frac15\rho^2an\Delta\ge\Delta n^{1-3\kappa'}/C$. This is enough, because $1-3\kappa'>\frac34>\frac{3\beta}4$.
\end{itemize}
We obtain, for each time $t$, matchings $M_t^\gamma$ of pairs outside $\Gamma$, disjoint for the different $\gamma\in\early$. If $\tm$ is a uniformly random time, then for $\gamma\in\early$:
\begin{enumerate}[label=\textup{(Q\arabic*)}]
\item\label{Q1} $\Prob(e\in M_\tm^\gamma)=(1\pm\eps_0)\frac{Y(e,\gamma)}{1-\rho}$ for every pair $e\notin\Gamma$;
\item\label{Q2} $M_t^\gamma$ leaves at most $\eps_0n$ columns and as many symbols uncovered; a given vertex is uncovered in at most $\eps_0n$ early rows, and it is not covered by $M_\tm^\gamma$ with probability at most $\eps_0$;
\item\label{Q3} $M_t^\gamma$ contains at least $K$ switches of every column $x$ and symbol $y$.
\end{enumerate}

\emph{Completing the early rows.} Fix $t$. For each $\gamma\in\early$ we match the uncovered columns with the uncovered symbols arbitrarily, and we treat the resulting triples $(\gamma;x,y)$ one after the other. With $U$ and $\ell$ as before, the candidates are the switches $uv\in M_t^\gamma$ of $x,y$ which have not been removed from the row $\gamma$, with $xu,yv\notin U$ and $\ell(u),\ell(v)\le B$. We choose one of them uniformly at random, remove $uv$ from the row $\gamma$, and add $xu$ and $yv$ to it and to $U$. This covers $x$ and $y$ and keeps $u$ and $v$ covered.

\emph{There are always at least $\frac K2$ candidates.} A vertex is treated as $x$ or $y$ at most $\eps_0n$ times, so all loads are at most $\eps_0n+B+1$. There are at most $\eps_0n$ steps in each row and $\eps_0n^2$ in total, so the sum of the loads is at most $4\eps_0n^2$, and at most $4\sqrt{\eps_0}\,n$ vertices have load greater than $B$. Each of them lies in at most one element of $M_t^\gamma$. Each edge of $U$ at $x$ or $y$ excludes at most one switch. So at most
$\eps_0n+4\sqrt{\eps_0}\,n+2(\eps_0n+B+1)\le10\sqrt{\eps_0}\,n\le\frac K2$ switches are excluded.

At the end each early row $\gamma$ has a perfect matching $F_\gamma$, and these matchings are disjoint. A pair $e\in M_\tm^\gamma$ is removed with probability at most $\eps_0n\cdot\frac2K=o(\eps)$, by \eqref{eq:smallpar}. A pair $e=zz'\in\Gamma$ enters $F_\gamma$ only if one of its ends is uncovered by $M_\tm^\gamma$ and the other one is chosen in the corresponding step. Hence, given $(\Gamma,\final)$,
\[
\Prob(e\in F_\gamma)=(1\pm o(\eps))\frac{Y(e,\gamma)}{1-\rho}\quad(e\notin\Gamma),\qquad\Prob(e\in F_\gamma)\le2\eps_0\cdot\frac2K=o\Bigl(\frac an\Bigr)\quad(e\in\Gamma).
\]

\emph{The final rows.} The pairs which are not used by the early rows form a $q$-regular bipartite graph, a union of $q$ perfect matchings by K\"onig's theorem. We give them to the rows of $\final$ by a uniformly random bijection. By the last formula and \ref{S2}, a pair $e\notin\Gamma$ is unused with probability at most $1-(1-o(\eps))(1-\eps-\theta)\le2\eps$. As $\Gamma$ and $\final$ are independent, the final rows contribute to $p(e,\gamma)$ at most
\[
\frac1q\cdot\eps(2\eps+\rho)\le\frac{3\eps^2}q=\frac{3\eps}n\le\frac a{200n}\le\frac{Y(e,\gamma)}{200}.
\]
The early rows contribute $\Prob(\gamma\in\early,e\notin\Gamma)\,(1\pm o(\eps))\frac{Y(e,\gamma)}{1-\rho}=(1-\eps)(1\pm o(\eps))Y(e,\gamma)$ for $e\notin\Gamma$, and $o(\frac an)$ for $e\in\Gamma$. Altogether $\abs{p-Y}\le\frac14Y$ for $n$ large. This proves Theorem~\ref{thm:small}. \qed

\section{Questions}\label{sec:questions}

\begin{question}
Can $\kappa/\log n$ in Theorem~\ref{thm:latin} be replaced by a constant $\kappa(c)>0$? What is the right lower bound? For Latin squares with entries at most $n^{-\beta}$ it is between $n^{-1-2\beta}$, up to a constant factor, and $n^{-1-\kappa'}$.
\end{question}

\begin{question}\label{q:sts}
Let $w$ be a function on the triples of $[n]$, with $n\equiv1,3\pmod6$, such that $\sum_{T\supset\{a,b\}}w(T)=1$ for every pair $\{a,b\}$ and $\frac cn\le w\le\frac\kappa{\log n}$. If $\kappa$ is small and $n$ is large, depending on $c$, is there a random Steiner triple system which contains each triple $T$ with probability $w(T)$?
\end{question}

We expect a positive answer to Question~\ref{q:sts}, but our method does not give it. For Latin squares and one-factorizations the probabilities of the last symbols or colours were controlled for free, by a symmetry of names. In a Steiner triple system there are no names left at the end: all points already belong to triples chosen before. One would need a random decomposition into triangles of the graph which remains, in which no triangle has too large a probability.

\section{Formal verification}\label{sec:formal}

{\emergencystretch=6em \leanstatus\par}

In the formal statements a random Latin square is a nonnegative function with sum $1$ on the finite set of Latin squares of order $n$. The formal proof of Theorem~\ref{thm:latin} has the same steps as Section~\ref{sec:latin}, with the constants of \S\ref{ss:const} for $\eps=\frac a{100}$, but it does not use a random process. For a given linear form $\lambda$ it follows the conditional expectation of $\lambda(L)$, and at each step it chooses, in the support of Birkhoff's distribution, a permutation for which this quantity, minus a multiple of the potential $\Phi$, is at least its mean. A separation argument, used twice, then gives the
distribution. So the statement of the theorem is verified, but \S\ref{ss:marg} and Lemma~\ref{lem:approx} as written here, which are also used for the other theorems, are not. The formal proof of Theorem~\ref{thm:ball} follows Section~\ref{sec:ball}.

The formal proof of Theorem~\ref{thm:onefact} uses neither Edmonds' theorem nor that of K\"uhn and Osthus. The vertex set is divided once and for all into two halves. The weights of the first colours are changed slightly, so that the graph left for the last colours has far fewer edges inside the halves than between them. At each step a random partition of the vertices into two sets of equal size is drawn, and Birkhoff's theorem is applied to the edges between these two sets. At the end a few colours absorb the edges inside the halves, with the help of Hall's theorem, and the remaining graph is regular and bipartite. We do not reproduce this proof here; an outline is given with the code.

\addtocontents{toc}{\protect\setcounter{tocdepth}{0}}
\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on an AI system, Claude (Anthropic; the model Opus~5.6, used through Claude Code). It contributed to all parts of the work: the search for the statements and for the proofs, including the main ideas, the bibliography, critical readings of the argument, the writing of the text and the figures, and
the formalization described in Section~\ref{sec:formal}. The author directed the work. No human expert has reviewed the proofs or the text.

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}